%% file: paper.tex
\documentclass[11pt]{article}
\usepackage[a4paper,margin=26mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}{Proposition}
\newcommand{\R}{\mathcal R}
\newcommand{\dd}{d_\infty}
\newcommand{\eps}{\varepsilon}

\title{Loss and phase-only nonreciprocity in coherent three-port scattering: sharp stability and the fourth port}
\author{Lin Tao\\\small Independent Researcher, Shanghai, China\\\href{mailto:teller.lin@outlook.com}{teller.lin@outlook.com}\\\href{https://orcid.org/0009-0004-1291-515X}{ORCID 0009-0004-1291-515X}}
\date{25 December 2026 (Rev. 11, AI disclosure, 27 December 2026)}
\begin{document}
\maketitle
\begin{abstract}
Can equal transmission intensities conceal nonreciprocal coherent amplitudes after independent input and output phase calibrations? For a passive static scattering matrix with three orthonormal propagating ports, we show that exact intensity symmetry and losslessness prohibit such a phase-only obstruction. For a loss defect of operator norm $\eps$, the largest distance in maximum entrywise complex amplitude to the rephasing orbit of symmetric contractions is of order $\sqrt\eps$. If every link magnitude is bounded below by a fixed $0<\alpha<2/3$, the sharp order is $\eps$. The endpoint $\alpha=2/3$ forces zero loss. Both lower bounds are realized by matrices with precisely one deficient singular mode, with explicit unitary four-port dilations. In particular, four is the minimum number of accessible lossless ports permitting a phase-only obstruction. For imperfect intensity symmetry we establish the sharp joint loss and power-imbalance orders. Ideal power-only trials require order $s^{-4}$ to resolve amplitude distance $s$ in lossless three-ports, or $s^{-2}$ on bright links. We exhibit exact power aliasing at distance of order $\sqrt\eps$ even with identical full loss operators, and an all-bright lossless four-port alias. With calibrated coherent input pairs but still basis-output counting, we restore the optimal $s^{-2}$ trial order uniformly for arbitrary contractions at any fixed port count. Among menus containing the basis and only pair-supported probes, two independent quadratures per pair are necessary and sufficient; missing one gives an exact reciprocal/nonreciprocal alias. For arbitrary coherent-input menus, universal reciprocity certification is equivalent to complex vector phase retrieval, not a weaker frame condition: every nonretrieving menu has a physical reciprocal/nonreciprocal alias. Even with all basis inputs fixed, $4n-4$ settings suffice generically; an explicit eight-setting three-port design is minimal. The sharp $s^{-2}$ shot order persists for every retrieving menu. Independent pair-phase offsets impose a sharp order-$s$ calibration requirement, unlike a common port rephasing. On the unitary subclass, a prescribed input subspace permits universal certification exactly when it contains a physical coordinate hyperplane. A retrieving menu on $n-1$ ports with $4n-8$ settings retains sharp $s^{-2}$ trials, and a loss cap of order $s$ is the sharp stability scale for an omitted-port design. On a three-port lossless device with one physical input omitted, exactly two settings suffice for exact certification, but four are necessary and sufficient for the sharp statistical shot order: every non-phase-retrieving fixed menu gives either an exact alias or a quartic statistical lower bound. Even with all three ports illuminated, every fixed three-command menu with Gram matrix real up to individual command phases (including any orthonormal basis) either has an exact alias or requires order at least $s^{-4}$ trials; every genuinely complex spanning triple also has a quartic lower bound, including the sparse and exceptional menus. Thus exactly four fixed commands are universally necessary and sufficient for the sharp statistical order, although two suffice for exact decision. A single independently randomized input phase after fixing two basis commands reduces the sharp shot-order menu to three settings, uniformly in a device fixed before the draw. Two diffuse random coherent commands instead fail even with exact probabilities, uniformly under bounded sampling densities including conditional adaptation. Singular two-command randomization remains open. The fixed-menu lower-bound constants can depend on the menu. The results concern a fixed-frequency amplitude model and not microscopic reciprocity, stochastic phase drift, or experimental hardware.
\end{abstract}

\section{Question and model}
In normalized propagating modes of a reciprocal scatterer, reciprocity constrains coherent amplitudes rather than merely powers. The general mode-overlap formulation of Lorentz reciprocity requires a symmetric product of the overlap and scattering matrices \cite{svendsen}; we restrict attention to orthonormal flux-normalized modes. The attainable reflection coefficients for prescribed singular values, with and without reciprocity, have been classified in \cite{guo}. Here the measured data include all transmission amplitudes and our question concerns a distance to a specific calibration orbit, not only a set of diagonal reflection coefficients. The general phase-reconstruction ambiguity of unistochastic matrices in dimensions three and four is well known \cite{bengtsson}; we do not claim a new classification of those matrices. Our quotient test and power-only trial cost concern fixed physical port labels, not reconstruction up to port permutations. Circular and other gauge-invariant multiport splitters have also been studied for optical interferometry \cite{schwarze}. The distinction between a potentially nonzero triangle phase and a phase-only obstruction of nonnegligible amplitude is central.

Let $S\in\mathbb C^{n\times n}$ be the amplitude map at a single fixed frequency, normalized so passivity is $S^*S\le I$. Independently unknown but fixed input and output port phases are represented by diagonal unitaries $D_1,D_2$. Define
\[
\R_n=\{D_1TD_2:T=T^T,\ \|T\|_{\rm op}\le 1\},
\quad
\dd(S,\R_n)=\inf_{V\in\R_n}\max_{ij}|S_{ij}-V_{ij}|.
\]
The comparator is deliberately this quotient. Not every physical reference-plane change allows independent phases. In particular membership in $\R_n$ does not identify a microscopic mechanism behind the observed map. Throughout, loss means $\eps=\|I-S^*S\|_{\rm op}$, the maximum power fraction escaping the observed ports for any coherent normalized input. An invisible port may carry the lost power; intrinsic dissipation is not assumed. Mutual intensity symmetry means $|S_{ij}|=|S_{ji}|$; complex amplitudes have a common fixed calibration across entries.

\begin{theorem}[Sharp three-port stability]
For $n=3$ and mutual intensity symmetry, write the common off-diagonal magnitudes in descending order $a\ge b\ge c$. For $0\le\eps<1$, $c=0$ implies $S\in\R_3$, and otherwise
\[
\dd(S,\R_3)\le \min\{c,\eps c/(ab)\}\le\sqrt\eps.
\]
The supremum at exact defect $\eps$ is $\Theta(\sqrt\eps)$ as $\eps\downarrow0$. On the subclass $c\ge\alpha$ for any fixed $0<\alpha<2/3$, it is $\Theta_\alpha(\eps)$. Both lower orders are attainable with a rank-one loss defect. The class $c\ge2/3$ contains only lossless matrices, and $c>2/3$ is impossible.
\end{theorem}
\begin{theorem}[Minimum accessible dimension]
No intensity-symmetric lossless matrix with at most three ports lies outside $\R_n$. There exist such matrices with four ports outside $\R_4$. For three observed ports, exactly one additional hidden port suffices for both sharp loss orders in Theorem 1.
\end{theorem}

\section{The triangle and its cofactor restriction}
For three ports define
\[
 A=S_{12}S_{23}S_{31},\qquad B=S_{21}S_{32}S_{13},\qquad \Delta=A-B .
\]
Both products acquire the same factor of unit modulus under $D_1 S D_2$. Thus $|\Delta|$ is invariant, and every $V\in\R_3$ has $\Delta(V)=0$. For mutual intensity symmetry this is also sufficient: choose row phases on a spanning tree to make the paired entries equal, which preserves passivity. If the support graph is a forest, this is all that is needed. If it contains the full triangle, $A=B$ imposes exactly the phase consistency around that cycle. Row phases alone suffice. This argument uses fixed diagonal rephasing, not general unitary similarity.

Let $K_{ij}$ denote the signed cofactor of $S_{ij}$. Expansion gives the elementary identity
\begin{equation}
\Delta=S_{ij}K_{ij}-S_{ji}K_{ji},
\qquad (i,j)=(1,2),(2,3),(3,1).
\label{eq:cof}
\end{equation}
If $S$ is unitary, $K_{ij}=(\det S)\overline{S}_{ij}$. Therefore $\Delta=(\det S)(|S_{ij}|^2-|S_{ji}|^2)$ for each listed pair. Losslessness and intensity symmetry force the phase obstruction to vanish.

For $\eps<1$ the contraction is invertible. Set $E=I-S^*S$. The identity $S^{-1}-S^*=ES^{-1}$ and the singular values $\sigma_1\ge\sigma_2\ge\sigma_3>0$ give
\[
\|\det S(S^{-1}-S^*)\|_{\rm op}
\le \eps\frac{|\det S|}{\sigma_3}
=\eps\sigma_1\sigma_2\le\eps.
\]
Since the adjugate is $\det S\, S^{-1}$, \eqref{eq:cof} implies
\begin{equation}
\left|\Delta-(\det S)(|S_{ij}|^2-|S_{ji}|^2)\right|
\le\eps(|S_{ij}|+|S_{ji}|).
\label{eq:stable}
\end{equation}
Choose the smallest link, using its cyclic orientation. With intensity symmetry, $|\Delta|\le 2\eps c$. Relabeling links if necessary, align the two larger links with row phases. The remaining pair then has difference of modulus $|\Delta|/(ab)$, also at most $2c$. If $S'$ denotes the rephased contraction, $(S'+S'^T)/2$ is a symmetric contraction by convexity and invariance of the operator norm under transpose. Undoing the phases leaves a member of $\R_3$ within half the remaining mismatch. Hence
\[
\dd(S,\R_3)\le\min(c,\eps c/(ab))\le\min(c,\eps/c).
\]
For $c\ge\alpha>0$, the latter is at most $\eps/\alpha$. This proves the converse bounds, including exact zero loss.

\section{Sharp rank-one-loss witnesses}
Let
\[
 C=\begin{pmatrix}0&1&0\\0&0&1\\1&0&0\end{pmatrix},\qquad
 u=(1,1,1)^T/\sqrt3,\qquad r=\sqrt{1-\eps}.
\]
The real circulant
\begin{equation}
 S_{\rm d}=rI+b(C-C^T),\qquad b=\sqrt{\eps/3}
\label{eq:dark}
\end{equation}
has eigenvalues $r,r\pm i\sqrt3 b$, so it is normal with $I-S_{\rm d}^*S_{\rm d}=\eps uu^*$. All off-diagonal magnitudes equal $b$, the triangle ratio is $-1$, and $\Delta(S_{\rm d})=2b^3$. For any $V\in\R_3$, set $d=\max_{ij}|(S_{\rm d})_{ij}-V_{ij}|$. If $d\ge b/2$ the lower bound is immediate. Otherwise every corresponding off-diagonal entry of $V$ has modulus at most $3b/2$. Telescoping the difference of each triple product yields
\[
 2b^3=|\Delta(S_{\rm d})-\Delta(V)|\le 6(3b/2)^2d.
\]
Thus $\dd(S_{\rm d},\R_3)\ge 4b/27$ and the square-root order is sharp. The cycle phase can be $\pi$ even as all its link amplitudes vanish.

For the bright class, consider instead the Hermitian circulant
\begin{equation}
 S_{\rm b}=\frac{rI+(r+i\sqrt3)C+(r-i\sqrt3)C^T}{3}.
\label{eq:bright}
\end{equation}
Its eigenvalues are $r,1,-1$ (the order of the last two is immaterial). Again $I-S_{\rm b}^*S_{\rm b}=\eps uu^*$. Each off-diagonal magnitude is $\sqrt{4-\eps}/3$, which tends to $2/3$, and
\[
 \Delta(S_{\rm b})=-\frac{2i\sqrt3}{9}\eps .
\]
For any two contractions, every entry has magnitude at most one, so telescoping gives $|\Delta(S)-\Delta(V)|\le6\max_{ij}|S_{ij}-V_{ij}|$. Consequently $\dd(S_{\rm b},\R_3)\ge\sqrt3\eps/27$. For each fixed $\alpha<2/3$ it belongs to the bright class for all sufficiently small positive $\eps$.

\paragraph{Endpoint.}
Suppose the smallest common magnitude $c\ge2/3$. Set $F=I-SS^*\ge0$ and $d_i=F_{ii}$. Then
\[
 |S_{ii}|\le\sqrt{1-2c^2-d_i}\le\sqrt{1/9-d_i}\le1/3-3d_i/2.
\]
Choose endpoints $i,j$ of an edge of modulus $c$. In the inner product of the two rows, the third-column product has magnitude at least $c^2$, whereas the other two sum in magnitude to at most $c(|S_{ii}|+|S_{jj}|)$. Hence
\[
 c(c-2/3)+\tfrac32 c(d_i+d_j)\le |F_{ij}|
 \le\sqrt{d_id_j}\le(d_i+d_j)/2 .
\]
Since $3c/2\ge1$, necessarily $c=2/3$ and $d_i=d_j=0$. Equality also forces the other links to be $2/3$: their product at the third column must be $c^2$ while each is at least $c$. Applying the same inequality to each pair gives all defect diagonals zero. Positivity then gives $F=0$. This completes Theorem 1, including the nontrivial domain of the bright asymptotic.

\section{A genuine fourth port}
Each witness above has $Su=ru$, $S^*u=ru$, and $I-S^*S=I-SS^*=\eps uu^*$. The matrix
\[
 U=\begin{pmatrix}S&\sqrt\eps\,u\\
 \sqrt\eps\,u^T&-r\end{pmatrix}
\]
is unitary by direct block multiplication using $r^2+\eps=1$. Incoming and outgoing magnitudes on the fourth port agree, and the original three-port block has symmetric intensities. Thus the full $U$ is a lossless intensity-symmetric four-port. Any $V\in\R_4$ has zero oriented-triangle difference on every triangle: the phases of its two directed products agree and the symmetric seed has equal products. Here the original triangle's $\Delta$ is nonzero for $\eps>0$. Therefore $U\notin\R_4$. For one or two ports, intensity symmetry leaves only isolated vertices or a single link, and row rephasing makes the matrix symmetric. Three lossless ports obey the cofactor condition above. Four is the smallest possible lossless accessible dimension for phase-only nonreciprocity under this gauge. The matrix $U$ implements a unitary dilation at the scattering-amplitude level; this is not a particular optical fabrication or a time-domain realization. One additional mode is necessary and sufficient for the sharp three-observed-port examples.

\section{Imperfect symmetry and finite precision}
The equality of intensities in the principal theorem is a model assumption. The following upper estimate illustrates its stability and is sharpened below for powers and trial counts.

\begin{proposition}
For a three-port contraction with $\eps<1$, let $\eta=\max_{i<j}\big||S_{ij}|-|S_{ji}|\big|$. Write $a\ge b\ge c$ for the sorted smaller directional magnitudes on the three links. For $c>0$,
\[
\dd(S,\R_3)\le\frac\eta2+\min\left(c,\frac{(\eps+\eta)(2c+\eta)}{2ab}\right).
\]
If $c=0$, the bound is $\eta/2$. In particular when $\eps+\eta\le1$, the distance is at most $2\sqrt{\eps+\eta}$, and when $c\ge\alpha>0$ it is $O_\alpha(\eps+\eta)$.
\end{proposition}
\begin{proof}
Align phases along the two largest links; differences there are at most $\eta$. A zero smaller link leaves the third difference at most $\eta$. Otherwise let $\phi$ be the residual cycle phase, so $\min(|A|,|B|)|e^{i\phi}-1|\le|\Delta|$ by the cosine law. Also $\min(|A|,|B|)\ge abc$. The residual pair differs by at most $\eta+c|e^{i\phi}-1|$, and also by at most $\eta+2c$. Equation \eqref{eq:stable} gives $|\Delta|\le(\eps+\eta)(2c+\eta)$ on that pair, using $|\det S|\le1$. Averaging and undoing phases proves the stated estimate. If $c\le\sqrt{\eps+\eta}$ use the first branch; otherwise $c\ge\eta$ and the second branch is at most $3(\eps+\eta)/(2c)$. Both imply the universal bound. The bright estimate follows since $ab\ge\alpha^2$ and $c\le1$.
\end{proof}

Independently, if a calibrated complex amplitude estimate $M$ obeys $\max_{ij}|M_{ij}-S_{ij}|\le\zeta$, the distance to the fixed closed set $\R_3$ differs from the true distance by at most $\zeta$. Thus a phase angle alone without amplitude calibration is not a meaningful sensitivity estimate. The loss bound concerns coherent input power, not a single measured beam or incoherent average. No apparatus-specific calibration, shot count, or robustness to frequency-dependent drift follows from these model results.

\section{Power-only data: deterministic and statistical resolution}
\label{sec:power}
The preceding upper bound is expressed in differences of amplitudes, even
though a phase-insensitive instrument measures powers. Let
\[
 \delta=\max_{i<j}||S_{ij}|^2-|S_{ji}|^2|,\qquad
 \eta=\max_{i<j}||S_{ij}|-|S_{ji}||.
\]
The following result uses upper bounds on loss and mismatch; in particular its
two-parameter lower bound need not fix both parameters at equality.
\begin{theorem}[Sharp joint resolution from power asymmetry]
For small $e,d\ge0$, the supremum of $\dd(S,\R_3)$ over
$\eps\le e$, $\delta\le d$ is
$\Theta(\max\{\sqrt e,d^{1/3}\})$.
On the subclass with both directional magnitudes on every link at least a
fixed $0<\alpha<2/3$, it is $\Theta_\alpha(\max\{e,d\})$.
The corresponding unrestricted supremum with $\eta\le h$ in place of
$\delta\le d$ is $\Theta(\max\{\sqrt e,\sqrt h\})$.
\end{theorem}
\begin{proof}
Let $a\ge b\ge c$ be the smaller magnitudes as before; $\eta\le\sqrt\delta$.
The tree alignment from the preceding proposition and \eqref{eq:stable} give
\[
 \dd(S,\R_3)\le\frac\eta2+
 \min\left(c,\frac{\delta+\eps(2c+\eta)}{2ab}\right).
\]
If $c=0$, use only $\eta/2$. Put $H=\max(\sqrt e,d^{1/3})$,
and suppose $H\le1$. If $c\le H$, use the first branch; otherwise
$\eta\le H<c$, $ab\ge c^2$ and
$d/c^2\le H$, $e/c\le H$. This proves the upper bound.
In the bright class $\eta\le d/(2\alpha)$ and $ab\ge\alpha^2$,
giving $O_\alpha(e+d)$. The amplitude-mismatch upper bound was proved in the
preceding proposition.

The loss-only lower bounds are \eqref{eq:dark} and \eqref{eq:bright}.
For mismatch alone take the real orthogonal matrix $U_\theta=
\exp(\theta(C-C^T))$, $\theta>0$. Its circulant coefficients are
\[
 a_\theta=1-2v,\quad b_\theta=v+w,\quad c_\theta=v-w,
 \quad v=\frac{1-\cos(\sqrt3\theta)}3,\quad
 w=\frac{\sin(\sqrt3\theta)}{\sqrt3}.
\]
Thus $v\sim\theta^2/2$, $w\sim\theta$, $\delta=4vw\sim2\theta^3$,
$\eta=2v\sim\theta^2$, and $\Delta=b_\theta^3-c_\theta^3\sim2\theta^3$.
All its off-diagonal magnitudes are $O(\theta)$.
As in the telescoping proof of \eqref{eq:dark}, either the candidate
distance exceeds $\theta/2$ or $|\Delta|\le O(\theta^2)\dd$
for that candidate, so $\dd=\Omega(\theta)$.
Choose $\theta$ a sufficiently small constant times $d^{1/3}$ or
$\sqrt h$, respectively.

In the bright subclass instead use $G U_\theta$ with the symmetric
orthogonal $G=2uu^T-I$. Its off-diagonal coefficients are
$2/3-\theta+O(\theta^2)$ and $2/3+\theta+O(\theta^2)$
because $G(C-C^T)=-(C-C^T)$.
Hence $\delta\sim8\theta/3$ and $\eta\sim2\theta$. Any member
of $\R_3$ has equal directional magnitudes and therefore distance at
least $\eta/2$. For every fixed $\alpha<2/3$ this family is admissible
at small $\theta$. Taking the larger of the two separate witnesses
completes the joint lower bounds.
\end{proof}

\paragraph{Observation model.}
A trial sends one normalized basis-port input $j$ into the same fixed $S$,
then reports the output port $i$ with probability $|S_{ij}|^2$ or the single
unobserved/loss label with probability $1-\sum_i|S_{ij}|^2$. Inputs can be
selected adaptively and randomly based on past reports. Conditional on the
selected input, the next report is independent of the past. Coherent
superpositions of inputs, interferometric output mixing, and input-dependent
calibration errors are excluded. The task is to test $S\in\R_3$ versus
$\dd(S,\R_3)\ge s$ with both worst-case errors at most $1/4$.

\begin{theorem}[Trial complexity and a calibrated-loss obstruction]
For lossless three-ports, the optimal hard number of power-only trials is
$\Theta(s^{-4})$ as $s\downarrow0$. In the bright subclass with fixed
$0<\alpha<2/3$ this improves to $\Theta_\alpha(s^{-2})$.
The respective upper orders remain valid with a known loss bound
$\eps\le e$ provided $e\le c_0s^2$ (unrestricted) or
$e\le c_\alpha s$ (bright), for sufficiently small constants.
However, given only $e>0$, in the full three-port class there are
two matrices with identical powers for every basis input and the
same full loss operator, one symmetric and one at distance
$\Omega(\sqrt e)$ from $\R_3$. No number of such trials can resolve that
alternative. In four accessible lossless ports even uniformly bright
matrices exhibit exact full-power indistinguishability.
\end{theorem}
\begin{proof}
For each of three basis inputs use $N$ independent trials and the
empirical probabilities $\hat p$. For every $p>0$,
\[
 \mathbb E(\sqrt{\hat p}-\sqrt p)^2
 \le \frac{\mathbb E(\hat p-p)^2}{p}\le 1/N,
\]
and the left side is zero for $p=0$. Markov's inequality and a union
bound on the nine observed entries yield simultaneous magnitude
accuracy $O(N^{-1/2})$ with probability at least $3/4$.
Under the null all reciprocal magnitudes coincide. For the alternative,
the preceding amplitude-mismatch bound forces $\eta\ge c s^2$
when $e\le c_0s^2$; the bright upper bound expressed in $\eta$ instead
forces $\eta\ge c_\alpha' s$ when $e\le c_\alpha s$.
Testing the maximum estimated directional magnitude difference
with threshold halfway to the guaranteed gap proves both upper bounds.

For the unrestricted lossless lower bound use $U_\theta$ above.
Set $q=(b_\theta^2+c_\theta^2)/2\sim\theta^2$. A symmetric unitary
$V_\varphi=\exp(i\varphi(C+C^T))$ has common off-diagonal
power $4\sin^2(3\varphi/2)/9$; choose the small real $\varphi$ so
this equals $q$. Its diagonal power equals $1-2q$, exactly the
same as for $U_\theta$. Their two off-diagonal powers differ from
$q$ by $\pm2vw=O(\theta^3)$. For any basis input the relative
entropy of the alternative report law against the null is bounded
by the chi-square divergence $2(2vw)^2/q=O(\theta^4)$.
The KL chain rule for the complete adaptive transcript gives
at most $O(n\theta^4)$ after $n$ trials: each conditional input-selection
rule is the same under the two hypotheses, and the next-report
divergence is uniformly bounded. Pinsker's inequality and the
required error sum at most $1/2$ require a positive constant KL.
The distance lower bound above permits $\theta$ a fixed multiple
of $s$, proving the trial converse.
In the bright subclass compare $G U_\theta$ against $G$.
All entries of $G$ have strictly positive powers, so the per-trial
chi-square divergence is $O(\theta^2)$, and the same argument
with its $\Omega(\theta)$ distance gives the second converse.

For the loss obstruction let $r=\sqrt{1-e}$, $b=\sqrt{e/3}$
and $z=-b/r+i\sqrt{1-b^2/r^2}$, with $0<e<3/4$. The
nonreciprocal matrix $S_{\rm d}$ in \eqref{eq:dark} has the same
entrywise powers as the symmetric matrix
\[
 T=rI+bz(C+C^T).
\]
In the common uniform mode and its orthogonal complement, $T$ has
eigenvalues $r+2bz$ and $r-bz$ respectively. Their squared magnitudes
are $r^2$ and $r^2+3b^2=1$ because $\Re z=-b/r$.
In particular $I-T^*T=euu^*=I-S_{\rm d}^*S_{\rm d}$,
so both are physical contractions (and both admit one-hidden-mode
unitary dilations), even sharing the entire calibrated loss quadratic
form. Their basis-port report distributions, including loss, are
identical, and remain so for arbitrary randomized adaptive sequences.
The earlier dark witness gives $\dd(S_{\rm d},\R_3)\ge4b/27$.
This is an exact alias, not merely a noisy small signal.

For the four-port statement, let $F_{jk}=i^{jk}/2$ for
$j,k=0,1,2,3$ and let $P$ exchange rows $0,1$. The symmetric
unitary $F$ and unitary $PF$ share every power $1/4$.
On the ordered triangle $(0,1,2)$ the two directed products of $PF$
are $i/8$ and $1/8$ respectively. Hence its distance is at least
$\sqrt2/48$ by the telescoping inequality for entries bounded by
one. Row permutation is a physical change of the fixed labeled
output map, not an allowed phase calibration. This gives identical
data even with all ports bright and loss exactly zero.
\end{proof}

These trial counts assume ideal port counting in the stated model and
an independent repetition resource; they do not specify incident optical
power, detector efficiency, or a hardware noise model. The power-only
obstructions do not apply to coherent amplitude tomography. The calibrated
loss result is a threshold up to absolute constants, not a sharp critical
prefactor; the bright lossy threshold is only a sufficient condition.

\input{coherent.tex}
\input{dense.tex}
\input{subspace.tex}
\input{shot-menu.tex}
\input{real-gram.tex}
\input{generic-triple.tex}

\input{universal-triple.tex}

\input{randomized-triple.tex}
\input{diffuse-two.tex}
\section{Scope and conclusion}
The cofactor identity and graph-phase consistency are elementary; they are used here to link the triangle test to the resource of loss. The distinction from fixed-singular-value reflection constraints \cite{guo} and gauge-invariant optical designs \cite{schwarze} is the complete weak-loss distance scaling under the same amplitude comparator, with matching witnesses and the exact bright endpoint. A bounded literature comparison is not a claim of exhaustive priority. The resulting decision is whether an observed phase-only obstruction could persist at a specified amplitude scale as losses shrink: not at all at three-port zero loss, at most square-root with dark links, at most linear with bright links, and already possible with a single extra port. The new power-only theorems distinguish a finite-sample task from exact lack of identifiability even with perfectly calibrated loss, and show the fourth-port obstruction persists when every link is bright. The equivalence to phase retrieval shows why a carefully selected coherent menu can certify the same property with linearly rather than quadratically many settings, while a phase-retrieval defect cannot be dismissed as irrelevant to reciprocity. The full-space converse rules out every fixed three-command coherent design for obtaining the sharp statistical order, including the genuine complex exceptional cases. A fourth setting is necessary and sufficient under these exact fixed-menu assumptions, but a randomized third command suffices for the sharp minimax shot order against a device fixed before the random draw. No extension to general quantum channels, time-varying settings, or inference of microscopic causality is claimed.

\paragraph{Reproducibility.} The companion symbolic checker evaluates the cofactor identities, loss matrices, triangle products and four-port dilations exactly with SymPy. Analytic inequalities are proved above; the checker does not replace those proofs.

\section*{AI disclosure}
The author formulated the research questions and directed the research. The AI assistant carried out the research and drafted most of the manuscript under the author's direction. The author personally checked and understood some, but not all, parts of the work.

\end{document}

%% file: coherent.tex
\section{Coherent input pairs recover the shot-noise order without output interference}
\label{sec:coherent}
Previous sections permit only basis input and basis output port counting.
Can known input superpositions, without output interferometry, resolve
the exact aliases and recover an ordinary inverse-square trial scaling
uniformly through dark ports? We now change only the admitted input
menu. Each trial sends one calibrated normalized vector $v\in\mathbb C^n$,
then reports output $i$ with probability $|(Sv)_i|^2$ or a single
loss label of probability $1-\|Sv\|^2$. The same unknown contraction
$S$ is used for all trials; reports are conditionally independent
given the chosen inputs. Input relative phases are fixed in the
laboratory basis across trials; unknown fixed diagonal calibration
phases are absorbed in $S$ and in the same orbit $\R_n$. No output
phase interference, collective input across trials, or externally
known full loss operator is required.

The polarization identity and phase retrieval for a vector modulo
global phase are established tools \cite{abfm,balanzou}. Here the
invariants of interest are reciprocity-orbit membership and its
entrywise amplitude distance, not recovery of an externally calibrated
matrix. We give a sharp restricted-menu requirement and the minimax
trial rate even when a row has arbitrary zeros or the contraction
is strongly lossy.

\begin{theorem}[Sharp pair-menu boundary]\label{cohermenu}
Fix $n\ge3$. Assume the available inputs include all basis vectors,
and other allowed inputs have two-coordinate support.
A fixed menu separates every contraction in $\R_n$ from every
contraction outside it using noiseless power reports if and only if
on every unordered coordinate pair it contains two probes with
nonzero amplitudes on both coordinates and relative phases
distinct modulo $\pi$. In particular the basis inputs and
\[
       \frac{e_j+e_k}{\sqrt2},\qquad
       \frac{e_j+i e_k}{\sqrt2},\qquad 1\le j<k\le n
       \tag{11}
\]
suffice, and $n^2$ inputs are minimal among fixed pair-only menus
containing all basis inputs. If any pair lacks two independent
quadratures, there exist a symmetric contraction and a contraction
at distance at least $1/81$ from $\R_n$ with exactly the same
report law on the entire allowed menu, including the loss label.
Adaptive selection from that incomplete menu cannot resolve
the pair.
\end{theorem}
\begin{proof}
For a row $x=(x_1,\ldots,x_n)$ of $S$, the basis outputs
determine $|x_j|^2$. A pair probe $\alpha e_j+\beta e^{i\phi}e_k$
with real $\alpha,\beta>0$, $\alpha^2+\beta^2=1$, gives
\[
 |\alpha x_j+\beta e^{i\phi}x_k|^2
  =\alpha^2|x_j|^2+\beta^2|x_k|^2+
       2\alpha\beta\Re(e^{-i\phi}x_j\overline{x_k}).
\]
Two independent quadratures recover $x_j\overline{x_k}$.
All pairs and the diagonal recover the rank-one matrix $(x_j\overline{x_k})_{jk}$ for each row, determining
that row up to one phase, including zero rows. The orbit
$\R_n$ is invariant under independent row phases, so this
determines membership, and in fact determines $\dd(S,\R_n)$ exactly.

For necessity let $i,j$ be a deficient pair and $k$ a third
coordinate. If pair $i,j$ has any probe, all its relative phases
are congruent to some $\phi_0$ modulo $\pi$; if none, choose
$\phi_0$ arbitrarily. Put $z=\exp(i(\pi/2-\phi_0))$ (here $i$ denotes
the imaginary unit). Let the only nonzero entries of the symmetric $T$ be
\[
 T_{ki}=T_{ik}=\rho,\quad T_{ij}=T_{ji}=\rho,\quad
 T_{kj}=T_{jk}=\rho z,\qquad \rho=1/3.
\]
Take $S$ equal to $T$ except $S_{kj}=-T_{kj}$. In the changed
row $k$, the real cross term $\Re(e^{-i\phi}T_{ki}\overline{T_{kj}})$
vanishes for every allowed phase $\phi=\phi_0\bmod\pi$.
Changing its sign therefore leaves every such power unchanged.
For every other pair the changed row has at most one nonzero
input component, so its power also agrees. Other rows are
unchanged, hence so is the loss label on every permitted input.
The absolute row and column sums are at most $2\rho$, yielding
operator norms at most $2\rho<1$ for both matrices.

Every reciprocal-orbit matrix has equal directed triangle products
on the distinct labels $(k,i,j)$. Those of $S$ differ by
$2\rho^3 z$. For any contraction $V\in\R_n$, all entries have
magnitude at most one, so the difference of the two products
is bounded in magnitude by $6\max_{ab}|S_{ab}-V_{ab}|$ by
telescoping. Consequently $\dd(S,\R_n)\ge\rho^3/3=1/81$.
The indistinguishability is for every input in the menu, not
only one fixed probing sequence. The same conditional report
law at every step gives identical adaptive transcript laws.
This establishes necessity on all contractions; it does not
assert the necessary menu size on the unitary-only subclass or
on a menu containing three-coordinate superpositions.
\end{proof}

\begin{theorem}[Optimal coherent-input trial count]\label{cohertrial}
For each fixed $n\ge3$ the minimax hard trial count for testing
$S\in\R_n$ against $\dd(S,\R_n)\ge s$ with each worst-case error
at most $1/4$ is $\Theta_n(s^{-2})$ as $s\downarrow0$.
The upper bound holds over all contractions using only (11) and
the basis inputs, with no positive lower bound on individual
transmission magnitudes or singular values.
The matching lower bound already holds on lossless contractions
and allows arbitrary normalized coherent input vectors,
adaptively and randomly selected from the full sphere.
\end{theorem}
\begin{proof}
First establish a uniform amplitude stability bound for (11).
For any two row vectors $x,y$ define $\delta$ to be the
maximum absolute difference of the \emph{magnitudes} of their
outputs on the entire stated input menu. Put
$M=\max_j\max(|x_j|,|y_j|)$. If $M\le2\delta$ the
entrywise distance up to phase is at most $4\delta$.
Otherwise, by exchanging $x,y$ choose a coordinate $a$ with
$|x_a|=M$ and $|y_a|\ge M-\delta>M/2$.
Rephase each row so its coordinate $a$ is nonnegative real.
On any basis or normalized balanced pair probe the magnitude
is at most $\sqrt2 M$. Thus the difference of two output
\emph{squared} magnitudes is at most $2\sqrt2 M\delta$.
The two polarization identities above imply
$|x_a\overline{x_j}-y_a\overline{y_j}|\le C M\delta$
for each $j$, with an absolute constant (each real or imaginary
part is a pair squared magnitude minus half the two basis
squared magnitudes, up to sign for reversed order).
Since $|x_a-y_a|\le\delta$, dividing by $M=x_a$ gives
$|x_j-y_j|\le(C+1)\delta$. Zero rows are handled by the small
$M$ case. The estimate does not divide an absolute intensity
error by an arbitrarily small entry: the square-root intensity
data give the factor $M$ in the product error.

For matrices $S,V$, write $\delta(S,V)$ for the maximum
magnitude discrepancy over all output labels and these
input vectors. Applying the row estimate independently gives
a diagonal unitary $D$ with
$\max_{ij}|S_{ij}-(DV)_{ij}|\le C'\delta(S,V)$.
If $V\in\R_n$ then $DV\in\R_n$, so
\[
  \inf_{V\in\R_n}\delta(S,V)\ge\dd(S,\R_n)/C'.
\]
The set $\R_n$ is compact. Measure each of the $n^2$ probe
types $N$ times. As in the previous section, every empirical
square-root probability has mean squared error at most $1/N$,
including the case of a zero true probability. Markov and a
union bound on $n^3$ entries give simultaneous magnitude
error at most $s/(3C')$ with probability at least $3/4$
if $N\ge C_n s^{-2}$. Test by the minimum maximum discrepancy
of the empirical magnitudes to the reciprocal-orbit predictions,
with threshold $s/(2C')$. The null lies below the threshold
on that high-probability event, while the alternative lies above it.
This is a finite-dimensional minimum and proves the upper bound
without requiring a numerically efficient fitting method.

For the lower bound choose the lossless three-port $U_\theta$
from the preceding section and compare it to identity; for
$n>3$ extend both by an identity block. The earlier directed
triangle estimate within those three labels gives distance
$\Omega(\theta)$, and $\|U_\theta-I\|_{\rm op}=O(\theta)$.
For every normalized coherent input $v$, the affinity of the
two output distributions is
\[
  \sum_i |(U_\theta v)_i|\,|v_i|
   =1-\tfrac12\|\,|U_\theta v|-|v|\,\|_2^2
   \ge 1-C\theta^2.
\]
The loss label is absent in both hypotheses. This bound is
uniform over the input including any exact dark output. For
an adaptive policy, condition on the shared random seed and
sum the square roots of the joint transcript probabilities
over the new report, step by step. At every common history
the chosen input rule is the same under the two hypotheses,
so after $M_0$ trials the transcript affinity is at least
$(1-C\theta^2)^{M_0}$; averaging over the seed preserves the
bound for the augmented transcript. Policies stopping earlier
can be padded with ignored trials. Total variation is at
most the square root of one minus the squared affinity by
Cauchy--Schwarz. The required error sum forces TV at least
$1/2$, hence $M_0=\Omega(\theta^{-2})$.
Choose $\theta$ a fixed multiple of $s$ to complete the converse.
\end{proof}

\begin{theorem}[Independent pair-phase calibration floor]\label{calfloor}
On the complete balanced pair menu, suppose each unordered pair
has one unknown fixed relative-phase offset $\xi_{jk}$ common to
its two quadratures, with $|\xi_{jk}|\le\kappa\le1$. Basis inputs
are unchanged. The offsets need not be differences of fixed
individual port phases. If $\kappa\le c s$ for a sufficiently
small absolute $c>0$, the preceding upper bound
$O_n(s^{-2})$ remains valid, uniformly over these offsets.
Conversely there is a symmetric/nonreciprocal contraction pair
at distance at least $\rho^3\kappa/12$ with $\rho=1/3$, and
allowable (possibly different) calibration offsets under
the two hypotheses, giving exactly identical reports on every
basis and pair probe. Thus a calibration uncertainty of order
the sought distance is an obstruction, not merely a sampling
penalty. The construction even applies to arbitrary relative
phase commands within the same two-coordinate support.
\end{theorem}
\begin{proof}
A balanced pair's actual normalized vector differs from its
nominal one by at most $|e^{i\xi}-1|/\sqrt2\le\kappa$ in norm.
Since $S$ is contractive, each output's square-root probability
differs from its nominal value by at most $\kappa$.
The preceding empirical error estimate adds at most another
$s/(6C')$ with probability $3/4$. For
$\kappa\le s/(6C')$ their sum is below $s/(3C')$, so the
same reciprocal-orbit discrepancy test succeeds.

For the converse use three distinct labels $i,j,k$ and
the matrix $T$ of the earlier triangle construction but set
$z=1$, all null offsets zero. Let $S$ differ only by
$S_{kj}=\rho e^{i\theta}$, $\theta=\kappa$. Use offset
$-\theta$ on the pair $(i,j)$ under the alternative and
zero on every other pair. (Label that pair in order $i,j$.)
In row $k$, the actual product of the phase of the second
input coordinate and of the changed matrix entry is exactly
the null product for every commanded phase. In row $i$ the
first of those two columns has zero entry, and in row $j$
the second has zero entry; the phase change affects no other
output power. All other rows are zero outside the embedded
triple. On other input pairs row $k$ has at most one
nonzero entry, and all other rows agree. Thus the entire
report distributions including loss coincide. Both matrices
have absolute row and column sums at most $2\rho<1$ and
are contractions. The directed triangle products of $S$
differ by $\rho^3(1-e^{i\theta})$; the same telescoping
bound gives distance at least $\rho^3|1-e^{i\theta}|/6
\ge\rho^3\kappa/12$.

The offset on one edge is not in general a difference of
individual port phases when the other two edge offsets vanish.
If offsets instead come from a single fixed set of port
phases, they are absorbed into the same diagonal input
rephasing of $S$ on \emph{all} probes, and the orbit distance
is unchanged. The obstruction concerns independent pair
calibrations, not this harmless gauge freedom.
\end{proof}

The comparison with basis-only counts is decisive even for
lossless three-port dark links: coherent input pairs change the
sharp $s^{-4}$ trial cost to $s^{-2}$. For arbitrary loss and
any fixed number of accessible ports the complete pair menu
also removes the basis-power aliases. A fixed pair menu missing
a quadrature can fail exactly, not merely be inefficient.
These are model resource statements, assuming stable coherent
input phase and ideal normalized single-input repetitions.
Only the specified static independent pair offsets are modeled; no stochastic phase drift, arbitrary per-probe calibration, coherent
output mixing, or real device resource claim is made.

%% file: dense.tex
\section{Arbitrary coherent menus: an exact equivalence to phase retrieval}
\label{sec:dense}
The quadratic count in Theorem~\ref{cohermenu} is a
restriction on pair-supported inputs, not necessarily a
fundamental cost of deciding reciprocity. With arbitrary
fixed coherent input vectors, a weaker decision than
matrix reconstruction might require a weaker condition
than complex phase retrieval. We now show that for this
amplitude comparator it does not: the two menu requirements
are exactly equivalent. The usual vector phase-retrieval
theorems, including generic sufficiency of \(4n-4\) measurements,
are due to the existing frame-theory literature
\cite{abfm,balanzou,conca,hmw}. The new operational
reduction is the embedding of \emph{every} missing row
phase retrieval into a reciprocal/nonreciprocal pair.
We also analyze menus that retain the prescribed basis
inputs and give an explicit optimal three-port example.

Let \(\mathcal V=(v_1,\ldots,v_m)\) be a fixed finite
list of normalized coherent inputs in \(\mathbb C^n\),
with no restriction on their coordinate supports.
It retrieves phases if the map
\(x\mapsto(|x^* v_\ell|^2)_\ell\) identifies every
\(x\in\mathbb C^n\) modulo an overall unit phase,
including the zero vector.

\begin{theorem}[Decision versus row phase retrieval]
\label{thm:menuequiv}
For every \(n\ge3\), the complete basis-output and
loss-label laws of a fixed menu \(\mathcal V\)
separate every reciprocal-orbit contraction from every
nonreciprocal-orbit contraction if and only if
\(\mathcal V\) retrieves phases.
Moreover if it retrieves phases, those laws determine
\(\dd(S,\R_n)\) with uniform Lipschitz stability in
the square roots of the observed probabilities over
all contractions, with a constant depending on the fixed
menu. Its hard independent trial complexity at fixed
two-sided error \(<1/2\) is \(\Theta_{\mathcal V,n}(s^{-2})\)
for the decision \(S\in\R_n\) versus
\(\dd(S,\R_n)\ge s\), as \(s\downarrow0\).
If the menu fails phase retrieval, there exist symmetric
and genuinely nonreciprocal contractions with exactly
identical report laws on every menu input. Thus there
is a positive resolution scale, depending on the menu,
below which even unlimited adaptive use of the menu
cannot certify reciprocity.
\end{theorem}

\paragraph{Every phase-retrieval ambiguity gives an alias.}
Sufficiency of phase retrieval holds by applying it to
the conjugate-transpose of each row of \(S\): independent
row phases do not change the distance to \(\R_n\).
Conversely suppose two columns \(x,y\) have identical
frame intensities but are not scalar phase multiples.
If some coordinate \(i\) has \(|x_i|\ne|y_i|\), take a
label \(k\ne i\). Make a symmetric matrix \(T_0\)
with row \(k\) equal to \(x^*\) and with column \(k\)
its transpose, and all other entries zero.
In \(S_0\) replace just row \(k\) by \(y^*\).
All rows except \(k\) agree, and all its observed
powers agree by assumption. Hence so does the loss
probability. But \(|(S_0)_{ki}|\ne|(S_0)_{ik}|\)
violates mutual intensity symmetry, a necessary property
of the reciprocal orbit.

Otherwise the coordinate magnitudes agree, so \(x,y\)
have the same support. Nontrivial relative phase ambiguity
implies distinct \(i,j\) in this support with
\(y_i x_j-y_j x_i\ne0\). Choose \(k\) distinct from both,
possible precisely because \(n\ge3\). Make \(T_0\) as
above with the additional entries
\((T_0)_{ij}=(T_0)_{ji}=1\). In \(S_0\) again replace
just row \(k\) by \(y^*\). Their complete reported laws
are the same on each input after a common scale factor.
The difference between directed triangle products
of \(S_0\) on \(k,i,j\) is the conjugate of
\(y_i x_j-y_j x_i\), nonzero; this is forbidden by the
same diagonal-phase comparator used throughout the paper.

In both cases scale both matrices by
\(\lambda=(1+\|S_0\|_{\rm F}+\|T_0\|_{\rm F})^{-1}>0\).
They are strict contractions (the Frobenius norm bounds
operator norm), and the normalized powers and loss
labels match exactly. Symmetry of \(T=\lambda T_0\)
is preserved. In the first case the distance of
\(S=\lambda S_0\) from the reciprocal orbit is at least
\(\lambda\big||x_i|-|y_i|\big|/2\), by the reverse
triangle inequality. In the second case the triangle
telescoping estimate gives distance at least
\(\lambda^3 |y_i x_j-y_j x_i|/6\), using the bound one
on entries of every contraction. These may be small but
are strictly positive. Equality of the single-trial laws
for every permitted setting extends to randomized
adaptive sequences by conditioning on the same history.
The claim does not require designing different
counterexamples after the experimental seed.

\paragraph{Uniform stability and shot count.}
For a retrieving menu write
\(L(Q)_\ell=v_\ell^* Q v_\ell\) on Hermitian matrices.
The cone of matrices \(xx^*-yy^*\) equals those Hermitian
matrices with at most one strictly positive and at most
one strictly negative eigenvalue (including rank one).
It is closed, and phase retrieval is precisely that
\(L\) has no nonzero kernel point in this cone.
Compactness of its Frobenius-unit section gives \(c>0\)
with
\[
  \|L(xx^*-yy^*)\|_\infty
    \ge c\|xx^*-yy^*\|_{\rm F}.
 \tag{M.1}
\]
This includes arbitrarily small or dark rows.
Put \(a=\|x\|\), \(b=\|y\|\), \(h=|x^*y|\)
and \(d=\inf_{|z|=1}\|x-zy\|\).
Then \(d^2=a^2+b^2-2h\); direct expansion gives
\[
 \|xx^*-yy^*\|_{\rm F}^2=a^4+b^4-2h^2
 \ \ge \tfrac12(a^2+b^2)d^2
 \ \ge \tfrac14(a+b)^2d^2.
\]
The first difference is
\(\tfrac12(a^2-b^2)^2+h(a^2+b^2-2h)\ge0\).
If the amplitude-deviation maximum
\(\delta=\max_\ell||x^*v_\ell|-|y^*v_\ell||\),
the left of (M.1) is at most \((a+b)\delta\) by
normalization of the input vectors. Dividing when
\(a+b>0\) gives \(d\le2\delta/c\), with the zero case
trivial. Aligning the phases of each row, the entrywise
distance of the aligned contractions is at most
\(2\delta/c\); the distance to \(\R_n\) is
one-Lipschitz in that norm and invariant under row
phases. This proves the stated stability.

For each of the fixed finite menu settings, repeat
\(N=O_{\mathcal V,n}(s^{-2})\) independent trials.
The same square-root-frequency concentration used in
Section~\ref{sec:coherent} estimates all output square
roots within a sufficiently small multiple of \(s\)
with any desired fixed joint confidence. Fit any
contraction consistent within this tolerance, which exists
on that event by the actual data (a minimizer exists
over the compact contraction set). The two contractions'
output square roots differ by at most twice the tolerance.
The stability estimate then separates the null and
distance-\(s\) alternative by a threshold at \(s/2\).
We make no claim about computational cost of a fit.
The lower bound of Theorem~\ref{cohertrial} allows
arbitrary normalized coherent inputs, including
adaptive choices, so applies also to each fixed
retrieving menu. If actual input unit vectors differ
from the nominal vectors by norm at most \(\kappa\),
up to a per-vector overall phase, each output square
root changes by at most \(\kappa\) for every contraction.
Thus the fixed-menu upper remains valid for
\(\kappa\le c_{\mathcal V,n}s\). A common diagonal
port rephasing of all input vectors is absorbed into
the comparator and is harmless. No matching calibration
converse for arbitrary dense-frame perturbations is
asserted; the earlier pair-offset obstruction remains
specific to that calibration class.

\paragraph{Keeping basis inputs and using only linear many settings.}
By the general sufficiency theorem of Conca et al.
\cite{conca}, \(4n-4\) generic unconstrained vectors
retrieve phases. The result needed here is that the
\(n\) basis vectors can be kept \emph{fixed}, and
only another \(3n-4\) generic vectors added:
\[
    m=n+(3n-4)=4n-4 .
 \tag{M.2}
\]
We give a dimension proof with the prescribed basis.
A nontrivial kernel matrix of the allowed inertia
must have zero diagonal, hence zero trace, and cannot
be rank one or semidefinite. Divide by its positive
eigenvalue to write \(Q=uu^*-ww^*\) with orthogonal
unit vectors \(u,w\). The equal diagonals force
\(|u_i|^2=|w_i|^2=p_i\) on their common support,
of some size \(2\le k\le n\). Choose overall phases
so their first nonzero entries are both positive
real. The common weight vector is in the interior
of a \(k-1\) simplex. The phases of \(u\) and the
relative phases \(\phi_i\) of \(w\) compared with \(u\)
each take \(k-1\) continuous parameters; set the first
relative phase to zero. Orthogonality imposes
\[
       \sum_i p_i e^{i\phi_i}=0 .
\]
If the phase vectors \(e^{i\phi_i}\) for \(i\ge2\)
are not all collinear over \(\mathbb R\), derivatives
with respect to these angles have real rank two,
giving dimension at most \(3k-5\).
If they are collinear, their weighted sum must
be the negative nonzero real \(p_1\), so each phase
is \(0\) or \(\pi\). The orthogonality condition
then requires the positive and negative groups
each to have mass one half. Only \(k-2\) weight
and \(k-1\) phase parameters remain, giving
dimension \(2k-3\le3k-5\). There are finitely many
supports and signs. The normalized matrix family,
which can also be described semialgebraically
by its rank, trace and squared norm, therefore has
real dimension at most \(3n-5\).

For each such \(Q\ne0\), the extra probe equation
\(v^*Qv=0\) is a nonzero real polynomial in \(2n\)
real coordinates; its zero set has dimension
at most \(2n-1\). For \(r=3n-4\) extra probes
the set of bad menus is the projection of the
semialgebraic incidence set, of dimension at most
\(3n-5+r(2n-1)=2nr-1\). It thus has Lebesgue
measure zero. Rescaling each nonzero vector to
unit norm leaves all kernel conditions invariant,
so generic normalized extra probes also work.
Compactness of the normalized kernel family gives
openness of the good menu set, and hence rational-complex
unnormalized vectors can be chosen before normalization.
No uniform-in-\(n\) conditioning or constructive search
complexity is asserted.

The minimal fixed-menu count for reciprocity is
therefore exactly the minimal number for complex
phase retrieval in that dimension, due to
Theorem~\ref{thm:menuequiv}. In general the topological
lower bounds of Heinosaari et al.~\cite{hmw},
as expressed for frames in Remark 5.6 of \cite{conca},
give at least \(4n-2s_2(n-1)-3\) settings, where \(s_2\)
counts ones in the binary expansion. In dimensions
\(n=2^k+1\), Proposition 5.4 of \cite{conca}
gives the stronger lower \(4n-4\), which (M.2) attains
even with basis inputs fixed. We do not assert
\(4n-4\) minimal in every dimension. In all dimensions
the count is linear in \(n\), unlike the quadratic
pair-only restriction.

\paragraph{An explicit optimal three-port menu.}
Keep the three basis inputs. Add the three imaginary
pair quadratures \(e_i+i e_j\) for \(i<j\), and the two
real three-port superpositions
\[
       (1,1,-1/2)^T,\qquad(1,-1/2,1)^T .
\]
Normalize every extra input. A Hermitian matrix invisible
to the basis has zero diagonal. The three imaginary
quadratures force its off-diagonals to be real. The two
three-port probes give the relations
\(Q_{12}-Q_{13}/2-Q_{23}/2=0\) and
\(-Q_{12}/2+Q_{13}-Q_{23}/2=0\).
They imply all three off-diagonal entries are equal.
The kernel is therefore the real span of the matrix
with zero diagonal and every off-diagonal equal to one,
whose eigenvalues are \(2,-1,-1\). Every nonzero point
has rank three and is not a difference of two
rank-one matrices. The resulting eight inputs retrieve
phases and are optimal by the dimension-three case
of the preceding theorem. The same proof supplies a
practical menu with no output interference; merely
dropping one of the nine pair-only inputs without
replacing others by multi-input probes does not work.
This is a new decision equivalence in the specified
amplitude model, not an identification of microscopic
reciprocity, a theorem for unitary-only scatterers,
or a bound on adaptive designs using unrestricted
new inputs rather than a fixed menu.

%% file: subspace.tex
\section{Exactly which input subspaces suffice when loss is controlled?}
\label{sec:subspace}
The preceding equivalence to complex phase retrieval tests arbitrary
contractions. It may be unnecessarily demanding for lossless
scatterers: orthogonality can recover unilluminated columns, but
only if the remaining ambiguity preserves physical port rephasing.
We resolve the possibility of certifying reciprocity using
\emph{all} coherent inputs in a prescribed subspace, and exhibit
a finite stable menu in the possible cases. Classical vector
phase retrieval \cite{conca,balanzou} supplies the row estimates;
unitary process tomography with squared matrix inner products
\cite{kimmel} is a different measurement model. We keep complete
basis-output power reports at the original fixed port labels.
There is no output interferometer.

For a complex linear subspace $E\subset\mathbb C^n$,
only normalized coherent commands $v\in E$ are allowed.
Recall the reciprocity orbit $\R_n$ of symmetric contractions;
we use the same distance $\dd(\cdot,\R_n)$ also for unitary
maps. A coordinate hyperplane means the span of all physical
input basis vectors except one. We do not identify arbitrary
rotations of the input Hilbert space with port rephasing.

\begin{theorem}[Exact input-subspace dichotomy]\label{thm:subspace}
Fix $n\ge3$. On the lossless unitary subclass, universal exact
reciprocity-orbit certification using coherent inputs from $E$
is possible if and only if $E$ contains a coordinate hyperplane.
Equivalently $E$ must be the full input space or one coordinate
hyperplane. In the possible proper-subspace case, $4n-8$
calibrated inputs in $E$ suffice, including its $n-1$ coordinate
basis inputs. They achieve worst-case error bounded away from
$1/2$ with $\Theta_{n,\mathrm{menu}}(s^{-2})$ trials for
distance separation $s\downarrow0$, including dark entries.
This is a sufficient finite-menu count, not a claim that the
count is optimal among unitary-only menus.

For every other $E$, even the full continuum of normalized
coherent inputs in $E$ admits a reciprocal unitary and a
nonreciprocal unitary giving identical complete output powers
for every allowed input, also under arbitrary adaptive selection.
The alternatives have nonzero physical amplitude distance
to $\R_n$. In particular it is not enough to illuminate an
arbitrary $(n-1)$-dimensional subspace.
\end{theorem}

\paragraph{Coordinate hyperplane and uniform stability.}
Without loss of labels let $E$ omit the last coordinate;
write $U=[A,u]$ for the measured $n-1$ columns and the last
column of a unitary. Choose the fixed retrieving menu in
$\mathbb C^{n-1}$ of the preceding dense-input result, now
embedded in $E$. For two-dimensional $E$ one may explicitly
use its basis and the two balanced pair quadratures (four settings).
In dimension three the previous eight-setting example applies.
For general $n-1$ the fixed-basis generic result gives $4(n-1)-4$
inputs.

From each output row's powers one recovers the row of $A$ up
to a scalar phase. More quantitatively, for two unitaries
$U=[A,u]$ and $V=[B,v]$ with maximum output amplitude-magnitude
discrepancy $q$ on this fixed menu, the compact phase-retrieval
bound in the preceding section shows that a diagonal unitary
$D$ satisfies
$\|A-DB\|_{\mathrm F}\le C q$.
This includes rows with zero measured amplitude: the square-root
rather than raw intensity discrepancy removes the dark-row
singularity. Replacing $V$ by $DV$, denote its last column again
by $v$. Orthogonality gives the actual rank-one projectors
\[
 uu^*=I-AA^*,\qquad vv^*=I-BB^*.
\]
Their Frobenius distance is at most
$2\|A-B\|_{\mathrm F}$ because both $A,B$ have operator
norm one. For unit columns the distance up to phase is at most
the rank-one projector Frobenius distance, by the elementary
identity $\|uu^*-vv^*\|_{\mathrm F}^2=2(1-|u^*v|^2)$.
Aligning the last column by its own input phase therefore
gives
\[
 \min_{D_1,D_2}\|U-D_1VD_2\|_{\max}\le C' q .\tag{US.1}
\]
The orbit distance is invariant under these genuine port
rephasings and is 1-Lipschitz in maximum entrywise amplitude.
Thus the measured magnitudes determine the desired distance
stably, without ever sending a photon into the omitted port.

With finitely many settings, repeat each independently.
The empirical square-root probabilities have mean squared
errors at most $1/N$ with $N$ repetitions (including exact
zeros), as proved earlier. Markov and a finite union bound
therefore give simultaneous error $O(N^{-1/2})$ at fixed
confidence. Fit the observed magnitudes by a unitary
(minimization over a compact set), and test its orbit
distance using (US.1); this gives the asserted upper shot
order. The earlier identity versus weak three-port rotation
pair, with identity on the other labels, is lossless and has
distance $\Omega(s)$ at amplitude difference $O(s)$.
Its per-query affinity is uniformly at least $1-Cs^2$ even
when arbitrary coherent inputs and adaptive policies are
permitted; the preceding affinity argument gives the
matching hard-$\Omega(s^{-2})$ lower bound.
The full-space case may simply use the same coordinate
hyperplane protocol.

\paragraph{A lossless alias for every other subspace.}
If $E$ is neither full nor a coordinate hyperplane, its
orthogonal complement contains a unit vector $z$ with
at least two nonzero physical coordinates. Indeed a
one-dimensional complement lies on a coordinate axis
precisely in the hyperplane case; in dimension at least
two, even if two independent vectors are coordinate
vectors their sum is not one. Let
$R_z=I-2zz^*$, which fixes $E$ pointwise. We will construct
a reciprocal unitary $U$ such that $UR_z$ is nonreciprocal.
Then their actual complex output amplitudes already agree
on $E$, which is stronger than equality of powers.
In particular this is not a statistical lower bound and
cannot be evaded by adaptive or randomized commands.

Choose a diagonal unitary $D$ with $z=D a$ for a real
nonnegative unit vector $a$. There is a real unit
vector $w\perp a$ and a pair of distinct coordinates $i,j$
with both
\[
       a_i a_j+w_i w_j\ne0,qquad
       w_i a_j-a_i w_j\ne0 .\tag{US.2}
\]
To see this, choose two nonzero coordinates $a_i,a_j$.
If $a$ has another nonzero coordinate $a_k$, choose a
normalized $w$ supported on $j,k$ perpendicular to $a$.
Then $w_i=0$, $w_j\ne0$ and both inequalities hold.
If $a$ has exactly two nonzero coordinates, take a third
physical coordinate $k$ (possible since $n\ge3$), and let
$w=\alpha(a_j e_i-a_i e_j)+\sqrt{1-\alpha^2}e_k$ with
$0<\alpha<1$. The two expressions in (US.2) are respectively
$(1-\alpha^2)a_i a_j$ and $\alpha(a_i^2+a_j^2)$.
Thus there is no generic-position or brightness requirement.

Set $b=(a+w)/\sqrt2$, $U_0=I-2bb^T$, a real symmetric
unitary, and $V_0=U_0(I-2aa^T)$. Multiplying the two
reflections directly gives
\[
 V_0=I-aa^T-ww^T+wa^T-aw^T .
\]
For the pair in (US.2), the off-diagonal entries have a
common real symmetric part $-(a_i a_j+w_i w_j)$ and
nonzero antisymmetric part $w_i a_j-a_i w_j$.
Their squared magnitudes differ because the product of
these parts is nonzero. Hence $V_0\notin\R_n$ even after
any allowed phases. Set $U=DU_0D^*$ and $V=DV_0D^*=UR_z$.
The diagonal transformations preserve the reciprocity
orbit and entry magnitudes, so this is the desired
physical alias. Since $\R_n$ is compact and the
magnitudes differ, the alternative has strictly positive
distance. This proves necessity of a coordinate
hyperplane even with exact amplitude readout on the
chosen subspace. It does not assert necessity of
phase retrieval within a coordinate hyperplane for
the binary task, or optimality of the finite menu size.

\begin{theorem}[Sharp omitted-port loss scale]\label{thm:nearloss}
Fix the retrieving menu on the coordinate hyperplane.
Let $0\le\eta<1$ be a known upper bound on loss
$\|I-S^*S\|_{\rm op}$. Uniformly over such contractions,
a fixed-confidence test with hard trial budget
$\Theta_{n,\mathrm{menu}}(s^{-2})$ exists when $\eta\le c s$
for a sufficiently small menu-dependent constant $c>0$.
Conversely for every $0<\eta<1$ there is a reciprocal
and nonreciprocal contraction pair of loss at most $\eta$
with distance at least $\eta/16$ in the alternative,
giving identical output probabilities including the loss
label for every input confined to that hyperplane.
Thus when the omitted-port design is used, the loss cap
must be of order the desired amplitude resolution or
smaller for a uniform positive result; larger shot budget
alone cannot remove the exact alias.
\end{theorem}

\begin{proof}
The polar unitary $U$ of any admissible contraction has
$\|S-U\|_{\rm op}\le1-\sqrt{1-\eta}\le\eta$.
For every normalized command the output amplitude magnitudes
then differ by at most $\eta$, even at dark outputs.
Ignore the loss label in the estimator (except as an outcome
when estimating the output probabilities). With sufficient
repetitions and the previous square-root concentration the
empirical magnitudes are within $\eta+O(N^{-1/2})$ of
the polar unitary on the full fixed menu. A unitary
minimizing that discrepancy has data within twice this
quantity of $U$, so (US.1) and the triangle inequality
give an estimate of the actual distance $\dd(S,\R_n)$
with error $O_{n,\mathrm{menu}}(\eta+N^{-1/2})$.
This proves the asserted test; the lossless universal
lower bound continues to apply. No assumption that the
polar unitary of a reciprocal contraction is reciprocal
is needed for this estimate.

For the exact obstruction let input coordinate $n$ be
omitted and set $S_0=(1-\eta/4)I$ and
$S_1=S_0+(\eta/8)e_1e_n^*$.
They are strict contractions because
$\|S_1\|_{\rm op}\le1-\eta/8$, and the smallest singular
value is at least $1-3\eta/8$, so loss is at most
$1-(1-3\eta/8)^2\le3\eta/4$.
The same bound holds for $S_0$. They agree exactly on
$E$ and therefore also in the loss probability there.
But $S_1$ has one directed magnitude $\eta/8$ with
its reverse zero. Every member of $\R_n$ has equal
paired magnitudes, so maximum entrywise distance is
at least $\eta/16$. The fixed pair works against the
entire input subspace and any adaptive policy.
\end{proof}

This is a different identifiability boundary from the
arbitrary-contraction result: exact unitarity permits omitting
one physical input port entirely, and one pays an unavoidable
order-loss ambiguity on relaxing it. For example with four
ports eight inputs supported on three fixed ports suffice
and with three ports four inputs supported on two ports
suffice for the optimal shot order (not the optimal count
for exact reciprocity); full four- or three-dimensional
vector phase retrieval is not required in this subclass.
There is no dimension-uniform conditioning claim, no
prediction of experimental loss, and no inference about
microscopic reciprocity from the quotient.

%% file: shot-menu.tex
\section{Exact versus statistically sharp setting counts on two illuminated ports}
\label{sec:shotmenu}
For three accessible lossless ports, two basis inputs suffice
for exact reciprocity, since the antisymmetric part of the
doubly stochastic power matrix is a single circulation.
Yet the nonreciprocal phase structure can be hidden to
higher order on dark links. We now close the statistical
setting-count question in the physically allowed proper
input subspace of Theorem~\ref{thm:subspace}. All commands
lie in $E=\operatorname{span}\{e_1,e_2\}$, and the same
complete three-output counting is used, without output
interferometry. A finite menu is fixed independently of
the separation parameter and of the unknown unitary;
a protocol may adaptively/randomly select from it.
The full three-dimensional input menu problem is distinct.

\begin{theorem}[Sharp omitted-port shot menu]\label{thm:shotmenu}
On the lossless three-port model, with one specified physical
input port omitted:
\begin{enumerate}
\item The minimum number of prescribed settings for universal
exact certification is two (the two illuminated basis ports).
\item A finite calibrated menu in the illuminated plane achieves
uniform $O(s^{-2})$ trials for amplitude-orbit separation
$s\downarrow0$ if and only if it is a complex vector
phase-retrieving menu on this plane. Thus four settings
are necessary and sufficient for this sharp shot order.
For any nonretrieving spanning menu there is either an exact
lossless alias or an $\Omega(s^{-4})$ trial lower bound,
even with adaptive selection from the menu. In particular,
when both illuminated basis commands belong to a
nonretrieving menu, exact certification remains possible
but the quartic trial lower bound holds.
\end{enumerate}
Constants may depend on the fixed menu; no lower bound
uniform over menus varying with $s$ is asserted.
\end{theorem}

\begin{proof}
The first statement follows from the three-port intensity
symmetry theorem and the row and column sums of unitary
powers: if the $12$ and $21$ powers agree, both remaining
opposite pairs agree by the zero row sums of the
antisymmetric part. A one-dimensional command space is
excluded even with its full continuum by
Theorem~\ref{thm:subspace}. For the second statement the
phase-retrieving upper and the unrestricted coherent
$\Omega(s^{-2})$ lower are already proved in that theorem.
We prove the new nonretrieving converse.

Identify the illuminated plane with $\mathbb C^2$.
For any spanning nonretrieving menu $\mathcal V$ there is
a nonzero Hermitian $2\times2$ matrix $H$ in the
measurement kernel, i.e. $v^*Hv=0$ for all $v\in\mathcal V$,
by the rank-one phase-retrieval difference criterion.
In dimension two, any nonzero kernel Hermitian must in
fact be indefinite: a positive or negative semidefinite
matrix with these zero quadratic forms annihilates the
span. If fewer than four settings are available, the
four-dimensional real Hermitian space has a nonzero
kernel (and a spanning menu has an indefinite one).
Thus phase retrieval on the plane needs at least four.
We address diagonal and nondiagonal $H$ separately.

\paragraph{A diagonal kernel gives an exact reciprocity alias.}
Write a scalar multiple as $H=\operatorname{diag}(p,-q)$
with $p,q>0$ and $\max(p,q)=1$.
Every allowed input satisfies $p|v_1|^2=q|v_2|^2$.
If $p=1>q$, take the symmetric real orthogonal matrix
\[
 U=\begin{pmatrix}1&0&0\\
     0&\sqrt q&\sqrt{1-q}\\
     0&\sqrt{1-q}&-\sqrt q\end{pmatrix}.
\]
Its first two output powers agree for every allowed
input. Swapping those two physical output rows yields
a unitary $V$ with identical reports and
$|V_{12}|^2=q$, $|V_{21}|^2=1$, so $V\notin\R_3$.
The case $q=1>p$ follows by exchanging the two input
and output port labels in the construction.
If $p=q=1$, the allowed vectors all have
$|v_1|=|v_2|$. Instead take
\[
 U=\frac13\begin{pmatrix}1&2&2\\2&-2&1\\2&1&-2\end{pmatrix}.
\]
This is symmetric orthogonal, and the first and third
output amplitude magnitudes on the illuminated plane
are $|v_1+2v_2|/3$ and $|2v_1+v_2|/3$, equal on
every allowed balanced input. Swap rows one and three.
The resulting unitary gives identical reports while
$|V_{12}|^2=1/9$, $|V_{21}|^2=4/9$.
All these examples use physical row labels, not
permutation equivalence of the test. Since every
candidate reciprocal matrix has equal paired magnitudes,
each alternative has a fixed positive distance to
the orbit. This proves exact failure for the indicated
menus.

\paragraph{A nondiagonal kernel hides the cycle phase to first order.}
Write $H=aa^*-bb^*$ using its nonzero positive
and negative eigendirections with spectral weights.
An input diagonal rephasing can make the offdiagonal
entry of $H$ real nonzero, so take $a,b$ real and
linearly independent for this argument; undo the
rephasing afterwards. For any fixed $t>0$ put
\[
 x=\cosh(t)a+i\sinh(t)b,\qquad
 y=-i\sinh(t)a+\cosh(t)b .
\]
Direct expansion gives $xx^*-yy^*=H$.
Both products $x_2\overline{x_1}$ and
$y_2\overline{y_1}$ have the same nonzero imaginary
part (up to its sign convention), proportional to
$\cosh(t)\sinh(t)(b_2a_1-a_2b_1)$; their real
parts differ by the nonzero real $H_{21}$.
Consequently both products are nonzero and are
not collinear as real two-dimensional vectors in
$\mathbb C$. Undoing the diagonal rephasing multiplies
both products by the same unit-modulus complex factor,
so preserves this fact. Also
$|x^*v|=|y^*v|$ for every menu vector by the
kernel identity. Choose a nonzero complex scalar $w$
with
\[
     \Re(w x_2\overline{x_1})=0,\qquad
     \Re(w y_2\overline{y_1})\ne0 .
\]
This is possible precisely because the two products
are not collinear.

For $z=x$ or $y$, define a skew-Hermitian generator
on the actual three ports by
\[
 K_z=\begin{pmatrix}
 0&w&-z_1\\
 -\overline w&0&-z_2\\
 \overline{z_1}&\overline{z_2}&0
 \end{pmatrix},\qquad U_z(\theta)=\exp(\theta K_z).
\]
All matrices $U_z$ are exactly unitary. The oriented
triple-product difference of the generator is
$\Delta(K_z)=-2\Re(w z_2\overline{z_1})$.
For $z=x$ it is zero, and all six offdiagonal
generator entries are nonzero with paired equal
magnitudes. The consistent cycle ratios therefore
give a diagonal unitary $D$ such that $D K_x D^*$
is symmetric: its squared diagonal phases solve
$D_i^2/D_j^2=(K_x)_{ji}/(K_x)_{ij}$, which is
consistent around the sole triangle.
Hence $D U_x(\theta)D^*$ is symmetric and the
entire family belongs to $\R_3$, not merely its
first-order approximation.
For $z=y$, the nonzero generator triangle difference
gives
\[
 \Delta(U_y(\theta))
     =\theta^3\Delta(K_y)+O(\theta^4).
\]
Every offdiagonal entry of $U_y(\theta)$ is
$O(\theta)$; telescoping the two products against
any reciprocal candidate within $O(\theta)$ in
maximum entrywise amplitude shows
$|\Delta(U_y)|\le C\theta^2\dd(U_y,\R_3)$
at a minimizing candidate. If the distance exceeds
a fixed multiple of $\theta$, the desired lower
bound is automatic. Thus $\dd(U_y,\R_3)\ge c\theta$
for all sufficiently small positive $\theta$.

For each $v\in\mathcal V$ the first two output
amplitudes of $U_x$ and $U_y$ differ by $O(\theta^2)$,
since their first-order generators on the illuminated
coordinates of those rows agree. The third starts
at zero, and its order-$\theta$ magnitudes are
$\theta |x^*v|=\theta |y^*v|$. The reverse triangle
inequality and uniform exponential remainder
therefore bound the difference of its magnitudes
by $C\theta^2$ as well. This argument includes an
exact zero of either leading amplitude and does
not divide by a dark output probability.
The single-shot affinity of the two three-output
probability laws is at least
\[
  1-\tfrac12\big\||U_xv|-|U_yv|\big\|_2^2
       \ \ge\ 1-C\theta^4 .
\]
For a fixed menu and a hard budget $N$, use the
same private seed and condition on each common
observable history. The conditional choices of
commands agree for this comparison and each
conditional affinity has the stated lower bound.
Iterate over the history (padding stopped runs),
giving transcript affinity at least
$(1-C\theta^4)^N$. The TV--affinity inequality
and the required decision error imply
$N\ge c'\theta^{-4}$. With $\theta$ a fixed multiple
of $s$ this is the claimed lower bound.

The diagonal and nondiagonal cases exhaust all
spanning nonretrieving menus. Nonspanning menus
already have exact aliases by the preceding
subspace theorem. If the two illuminated basis
commands belong to a nonretrieving menu, the
kernel has zero diagonal entries, so the latter
construction gives the quartic cost converse.
An upper bound matching the quartic lower for every
nonretrieving omitted-port menu is not asserted.
\end{proof}

%% file: real-gram.tex
\section{Full-space menus with a real Gram matrix}
An arbitrary three-setting menu can span all three input ports, so the
previous proper-subspace converse does not apply. We now exclude the
entire class of triples whose Gram matrix is real after individual command
phases, including every orthonormal input basis. This condition is weaker
than being real up to physical port phases; the distinction is decisive.

\begin{theorem}[Three real-Gram commands cannot be statistically sharp]
Let $v^1,v^2,v^3\in\mathbb C^3$ be a fixed normalized spanning menu with
$v^{j*}v^k$ real after adjusting individual command phases. In the
lossless three-port model:
\begin{enumerate}
\item If the antiunitary fixing these phase-adjusted commands is not
coordinatewise conjugation followed by a diagonal phase, there is an
exact reciprocal/nonreciprocal alias on this menu.
\item Otherwise, every protocol testing $d_\infty(U,\mathcal R_3)=0$
against $d_\infty(U,\mathcal R_3)\ge s$ with both errors at most $1/4$
requires $\Omega_{\rm menu}(s^{-4})$ trials, even with randomized
adaptive selection among the three commands.
\end{enumerate}
In particular no fixed orthonormal input basis, however coherently mixed,
achieves the optimal $O(s^{-2})$ trial order. Four unrestricted commands suffice by
Theorem~11. More precisely any
three-command statistically sharp design would have to have a
genuinely complex Gram matrix, not made real by command phases.
The result does not rule out such a complex triple.
\end{theorem}

\begin{proof}
\emph{A real Gram matrix need not correspond to physical real ports.}
Absorb the individually irrelevant command phases. With $X$ the
invertible matrix of commands, $X^*X$ is real positive definite, and
$X=W(X^*X)^{1/2}$ with $W$ unitary. Put $Z=WW^T$; $Z$ is symmetric
unitary, and $Z\bar v^k=v^k$ for all $k$. Thus for every unitary $U$,
$V=\bar U Z^*$ has precisely the same complete output powers as $U$.
The antiunitary $Z$ followed by conjugation is fixed by the spanning
phase-adjusted commands. If $Z$ is diagonal, choosing a diagonal square
root $D$ of $Z$ makes $D^*v^k$ real. Changing the input menu by $D^*$ and
the unknown matrix by right multiplication by $D$ preserves the physical
reciprocity distance. We handle that case below.

If $Z$ is not diagonal, we claim there exists a real symmetric
orthogonal $R$ for which $RZ^*$ fails paired intensity symmetry.
Write $M=Z^*$, also symmetric. Suppose the contrary and fix distinct
$i,j,k$. Choose $R$ which leaves coordinate $j$ fixed and has block
$\begin{pmatrix}\cos t&\sin t\\\sin t&-\cos t\end{pmatrix}$
on $i,k$. For every real $t$ the assumed symmetry gives
\[
 |\cos t\,M_{ij}+\sin t\,M_{kj}|^2=|M_{ji}|^2=|M_{ij}|^2.
\]
Consequently $|M_{ij}|=|M_{kj}|$ and
$\operatorname{Re}(M_{ij}\overline{M_{kj}})=0$. Applying this for
each $j$ makes all three offdiagonal magnitudes equal. If nonzero,
the three offdiagonal complex numbers would be pairwise orthogonal
in the two-dimensional real plane, which is impossible. Hence $M$
would be diagonal, a contradiction. Taking $U=R$ gives the exact alias
$V=RM$; $R$ is symmetric, but $V$ has a nonzero power circulation, so
its distance to the closed reciprocity orbit is strictly positive.
This part in fact applies to any number of commands fixed by the same
non-coordinate antiunitary, not merely three.

\emph{Real commands: hiding a first-order amplitude obstruction.}
Now take the three commands real. Use real skew-symmetric $A$ with
cyclic entries $A_{12}=a,A_{23}=b,A_{31}=c$ and real symmetric
zero-diagonal $B$ with cyclic entries $(p,q,r)$. Let
$K=A+iB$ and $U_{A,B}(t)=\exp(tK)$.
The cycle difference of $K$ is
\[
 \Delta(K)=2\operatorname{Re}[(a+ip)(b+iq)(c+ir)]
 =2[abc-aqr-bpr-cpq].
\]
For fixed $A$, at a command $v$ and row $i$ with $v_i\ne0$, the
magnitude of the observed amplitude equals
$|v_i|+t\operatorname{sgn}(v_i)(Av)_i+O(t^2)$.
At a row with $v_i=0$ it equals
$t\sqrt{(Av)_i^2+(Bv)_i^2}+O(t^2)$ as $t\downarrow0$.
Accordingly, to obtain a quadratic magnitude discrepancy it suffices
to find two choices $B,B'$ with
\[
 |(Bv)_i|=|(B'v)_i|\quad(v_i=0),\qquad
 d(B):=(qr,pr,pq)\ne d(B').
 \tag{RG.1}
\]
These conditions compare actual observed dark outputs, not just linear
derivatives of powers.

Here is an elementary finite-dimensional proof of (RG.1), including
all sparse commands. A normalized real command supported on one
coordinate (called a basis command here) gives the two separate
magnitudes of the incident $B$ edges. A two-supported command gives
one form involving the two edges connected to its missing coordinate.
A full-support command gives no form. There are no other dark forms.
If there are at most three forms and their span has rank below three,
take a nonzero vector $h$ in their kernel and vary $(p,q,r)$ by $h$.
For some starting vector the pair products change: if $h_j\ne0$,
vary a different starting coordinate $k$ in the difference
$(x_j+h_j)(x_k+h_k)-x_jx_k$. If the three forms are independent,
conjugate a single sign flip by their invertible real measurement
matrix to obtain a linear map $T$ with all magnitudes preserved
and $T\ne\pm I$. Some $x$ satisfies $d(Tx)\ne d(x)$: on the open set
of vectors with all three entries nonzero, equality of all three
pair products implies $Tx=\pm x$, which cannot hold on an open
set for a linear map other than $\pm I$.

For two or three basis commands all distinct edge magnitudes are
fixed, and the remaining command (if any) can constrain at most a
single pair of edges. Change the sign of an edge outside that pair,
with all entries nonzero. Repeated basis commands can just be treated
as one command. The only remaining case with more than three separate
forms is a basis command on port 1 (up to simultaneous relabeling)
and two two-supported commands. Write the incident edges $p=B_{12}$,
$r=B_{13}$ and the nonincident $q=B_{23}$. The basis command fixes
$|p|,|r|$. If both other commands miss port 1, $q$ is unconstrained.
If one misses port 1 and one misses port 2 or 3, keep $p,r$ fixed
and reflect $q$ about the zero of the latter linear form; choose
nonzero $p,r$ and $q$ not at that zero. If both miss port 2, the
edge $r$ can change sign; if both miss port 3, change the sign of
$p$. Finally, if one misses port 2 and the other misses port 3,
their forms are $\alpha p+\beta q$ and $\gamma r+\delta q$ with
all four coefficients nonzero. Choose nonzero $p$ and
$r=\alpha\delta p/(\beta\gamma)$, keep these fixed, and replace
$q$ by $-q-2\alpha p/\beta$ with $q\ne-\alpha p/\beta$.
Both forms change sign and the pair products change.
This exhausts at most three commands and proves (RG.1).

\emph{Exact null and separated alternative.}
We can choose $A$ so that the triangle of $K=A+iB$ vanishes
but that of $K'=A+iB'$ does not. Indeed, write $d=d(B)$,
$e=d(B')-d\ne0$. We need $abc=d_1a+d_2b+d_3c$ and
$e_1a+e_2b+e_3c\ne0$. If $d=0$, choose one cyclic coordinate
zero and the others so that the nonzero linear form does not vanish.
If $d\ne0$, cyclically label so that $(d_1,d_2)\ne(0,0)$ and put
$c=(d_1a+d_2b)/(ab-d_3)$. Multiplication of the second condition
by $ab-d_3$ gives a polynomial in $a,b$ that is not identically
zero: the cubic coefficients force $e_1=e_2=0$ if it were zero,
and then the remaining nonzero numerator forces $e_3=0$.
Choose $a,b$ away from its zero set and $ab=d_3$.
All these choices are independent of $t$.

A skew-Hermitian generator with vanishing triangle and equal paired
magnitudes can be made symmetric by diagonal unitary conjugation:
on each nonzero paired edge take the phase-square ratio
$D_i^2/D_j^2=K_{ji}/K_{ij}$. The only possible cycle is consistent
by the vanishing triangle; when an edge is zero there is no cycle.
Exponentiating shows $U_{A,B}(t)\in\mathcal R_3$ exactly. On the other
hand $\Delta(U_{A,B'}(t))=t^3\Delta(K')+O(t^4)$ with nonzero
coefficient. As in the previous section all offdiagonal entries
are $O(t)$, and telescoping the two products against a reciprocal
contraction within $O(t)$ gives
$|\Delta(U_{A,B'}(t))|\le C t^2d_\infty(U_{A,B'}(t),\mathcal R_3)$.
If the distance is larger than a fixed multiple of $t$, the
lower bound is immediate. Thus the alternative is at distance
at least $ct$ for sufficiently small $t$.

For each command, (RG.1) and the magnitude expansions give
\[\big\||U_{A,B}(t)v|-|U_{A,B'}(t)v|\big\|_2=O(t^2).\]
For the dark coordinates the reverse triangle inequality controls
the error also when the leading term vanishes. The per-command
affinity is therefore at least $1-Ct^4$. Iterating over the common
history and private random seed as in Theorem~11 gives a transcript
affinity at least $(1-Ct^4)^N$ for a hard trial budget $N$.
The total variation required by the two errors forces
$N\ge c't^{-4}$; take $t=s/c$ with $s$ small. This completes
the proof.
\end{proof}

The four-setting sufficient menu of Theorem~11 is not constrained to
have a real Gram matrix; it uses two different pair quadratures. In fact,
if four commands have a real Gram matrix and do attain the sharp
order, they would have to be fixed by a coordinate antiunitary by the
first part above. We do not claim any such four-command design here.
The provable conclusion about the overall setting count is that
three orthonormal or real-Gram commands cannot attain the
optimal trial order, while four unrestricted commands can. A
genuinely complex spanning triple is considered in the following section.

%% file: generic-triple.tex
\section{Generic complex full-space triples}
The previous theorem leaves genuinely complex nonorthogonal triples. We now show that a generic triple in that class also fails to achieve the sharp shot order. The obstruction is different from a common antiunitary symmetry: we choose a reciprocal operating point at which one command is exactly concentrated in a single output. The remaining two commands generically have an invisible tangent that crosses the reciprocity boundary.

\begin{theorem}[Generic three-command quartic converse]\label{thm:generic-triple}
On a lossless three-port device, there is an open dense, full-measure set of fixed normalized spanning three-command menus for which testing reciprocal amplitude orbit membership against distance at least $s$ requires $\Omega_{\rm menu}(s^{-4})$ trials with both errors at most $1/4$, including randomized and adaptive selection among the fixed menu. For each fixed full-support first command, almost every choice of the other two is covered. The set contains genuinely complex Gram triples. The result does not exclude all exceptional complex triples or menus depending on $s$.
\end{theorem}
\begin{proof}
Write the first command as $v^1=D^*r$ where $D$ is diagonal unitary and $r_i=|v_i^1|>0$. The real symmetric orthogonal Householder reflection
\[
 R=I-2nn^T,\qquad n=\frac{r-e_1}{\|r-e_1\|}
\]
satisfies $Rr=e_1$ and $Re_1=r$. Thus $U_0=RD$ is reciprocal in the rephasing orbit and $U_0v^1=e_1$.

For a unitary three-port, reciprocity is equivalent to the single circulation condition
\[
 c(U)=|U_{12}|^2-|U_{21}|^2=0
\]
by the row and column sums of its squared moduli and the earlier three-port cofactor result. Let $\ell(K)=\frac{d}{dt}c(e^{tK}U_0)|_{t=0}$, for skew-Hermitian $K$. Let $B$ have entries $B_{23}=1,B_{32}=-1$ and zero elsewhere. The first row of $BU_0$ vanishes; the derivative of $|U_{21}|^2$ is $2r_2r_3$, hence
\[
 \ell(B)=-2r_2r_3\ne0.
\]
In particular the reciprocity condition is a regular scalar constraint here. If $\ell(K)=0$, the implicit function theorem provides $h(t)=O(t^2)$ with $c(e^{tK+h(t)B}U_0)=0$ exactly.

Set $w^j=U_0v^j$, $j=2,3$, and suppose both have full support (a generic condition). On the six-dimensional real space of offdiagonal skew-Hermitian generators define the four-output derivative
\[
 L_{ji}(K)=2\operatorname{Re}((Kw^j)_i\overline{w^j_i}),
 \qquad j=2,3,\quad i=1,2.
\]
The third output in each command is fixed by normalization. Consider the sufficient rank test
\begin{equation}\label{eq:genericrank}
 \operatorname{rank}L=4,\qquad
 \operatorname{rank}\begin{pmatrix} L\\ \ell\end{pmatrix}=5.
\end{equation}
Then there exists $\Delta\in\ker L$ with $\ell(\Delta)\ne0$. The rank conditions are open and hold almost everywhere for each fixed full-support $v^1$. To verify the latter rigorously, consider
\[
 w^2=(1,1,i)^T/\sqrt3,\qquad
 w^3=(i,1,2i)^T/\sqrt6 .
\]
These have full support and together with $e_1$ span. Their Gram cyclic product is $(1-3i)/18$, not real, so no command-phase adjustment makes the Gram real. In both commands $w_3\overline{w_2}$ is purely imaginary, hence $L(B)=0$. But $\ell(B)\ne0$ for every such $v^1$. To show $\operatorname{rank}L=4$, write cyclic entries $K_{12}=a,K_{23}=b,K_{31}=d$ and set $b=0$. The two power derivatives (divided by 2) are
\[
 \operatorname{Re}(a w_2\overline{w_1})
 -\operatorname{Re}(d w_1\overline{w_3}),\qquad
 -\operatorname{Re}(a w_2\overline{w_1}).
\]
Across the two commands the two coefficients of $a$ are proportional to $1,-i$, and those of $d$ to $-i,2$, with nonzero real factors. These give two independent real forms of each complex variable, so the four derivatives are independent. This proves the rank test at an explicit point. Nonvanishing minors are real analytic on the connected product of command unit spheres, so their failure has measure zero and empty interior. Unitary transformation back to $v^2,v^3$ preserves that conclusion. Full support and spanning likewise hold generically. By Fubini, and continuity of $R,D$ in the domain of full-support $v^1$, the resulting triple set is open dense and full measure. In particular it includes an open neighborhood of the complex Gram example just given.

For any menu satisfying \eqref{eq:genericrank}, choose
\[
 K_0=\frac{\ell(\Delta)}{2\ell(B)}B,\qquad K_\pm=K_0\pm\Delta/2.
\]
We have $\ell(K_-)=0$, $\ell(K_+)=\ell(\Delta)\ne0$. Consider the exact unitary paths
\[
 U_-(t)=e^{tK_-+h(t)B}U_0,\qquad U_+(t)=e^{tK_+}U_0
\]
where $h$ is the reciprocal correction above. Then $U_-$ is reciprocal, while $c(U_+(t))=t\ell(\Delta)+O(t^2)$. Every reciprocal contraction has paired intensity symmetry, hence $|c(U)|\le4\,\dd(U,\R_3)$ by the entrywise amplitude bound. The alternative therefore has amplitude-orbit distance at least $c_{\rm menu}t$ for sufficiently small positive $t$.

For the first command, on each dark row $i=2,3$ the leading magnitudes are $t|(K_\pm)_{i1}|$, which agree since $K_0$ has zero first column. If that leading magnitude is zero, both are $O(t^2)$. The bright first output has magnitude $1+O(t^2)$ on either path. For $j=2,3$, the output powers agree to first order because $L(\Delta)=0$, including the third by normalization; all their initial magnitudes are nonzero. Thus the actual output magnitudes agree to $O_{\rm menu}(t^2)$ for all three commands and every output. This is a magnitude statement even in the dark outputs, not merely a vanishing power derivative.

The squared Hellinger discrepancy of a categorical output record is the sum of squared magnitude differences, hence $O_{\rm menu}(t^4)$. For any adaptive randomized choice among the fixed commands, the conditional affinities are at least $1-C_{\rm menu}t^4$. Iteration over common histories and random seeds gives transcript affinity at least $(1-C_{\rm menu}t^4)^N$ for hard budget $N$. The total variation required by the stated errors forces $N=\Omega_{\rm menu}(t^{-4})$. Choosing $t$ proportional to the desired separation $s$ establishes the result.
\end{proof}

Four unrestricted fixed settings already attain the sharp order by the omitted-port construction. Theorems above rule out all real-Gram triples and now almost every complex triple as well. Any exceptional sharp three-command menu would have to evade the rank test for every possible full-support first command (and the real-Gram theorem). This isolates an exceptional lower-dimensional set; it is not a universal four-setting minimum. In particular the following section eliminates the remaining exceptional designs.

%% file: universal-triple.tex
\section{The universal fixed three-command obstruction}
The previous section proved a generic complex converse using a single reciprocal operating point. We now vary the reciprocal completion of that point and close the exceptional class, including the sparsely supported genuinely complex menus. The conclusion is a universal fixed-menu statement, not a restriction on adaptively generated new commands.

\begin{theorem}[Exact minimum statistically sharp setting count]\label{thm:four-all}
For a lossless three-port device, every fixed menu of at most three normalized coherent input commands has either an exact reciprocal/nonreciprocal alias or requires $\Omega_{\rm menu}(s^{-4})$ independent output-count trials to test reciprocal amplitude-orbit membership against distance at least $s$, with both errors at most $1/4$, even under adaptive randomized selection from the menu. Consequently four is the minimum number of fixed commands for the optimal $O(s^{-2})$ hard statistical order. For universal \emph{exact} certification, two fixed commands suffice and are necessary. The constants are menu-dependent, and the theorem does not apply to menus changing with $s$.
\end{theorem}
\begin{proof}
Nonspanning menus are already covered by the input-subspace and omitted-port results: outside a physical coordinate hyperplane there is an exact alias, and on that hyperplane at most three commands cannot retrieve every two-component vector phase, so the earlier quartic-or-alias converse applies. Spanning real-Gram menus are covered by Theorem~12. It remains to exclude genuinely complex spanning triples.

We use the tangent construction from Theorem~\ref{thm:generic-triple}, in its slightly more general form: it suffices that at some reciprocal $U_0$ one command is mapped to $e_1$, the other two outputs are fully supported, and an offdiagonal skew-Hermitian tangent $\Delta$ is invisible to their power derivatives but has nonzero circulation derivative $\ell(\Delta)$. No rank-four assumption is needed if such a vector is found. The construction there makes one family exactly reciprocal by the implicit function theorem and matches dark magnitudes on the first command, giving the same full quartic lower bound.

\paragraph{A circle of reciprocal operating points.}
A genuinely complex Gram triangle has all three pair overlaps nonzero and nonreal cyclic product: if an overlap is zero or the product is real, the command phases can be chosen to make the Gram real. By a common diagonal input rephasing and individual command phases, write the first command as a real normalized vector $r$ with $r_i\ge0$, and choose the other commands so that $p_j=r^T v^j>0$, $j=2,3$. Their mutual inner product now has nonzero imaginary part. Simultaneous relabeling of ports is harmless. Select a bright port (label 1) with $r_2,r_3>0$. Define
\[
 h=\sqrt{r_2^2+r_3^2},\quad A=r_2/h,\quad B=r_3/h,\qquad
 a=(h,-r_1 A,-r_1 B)^T,\quad b=(0,B,-A)^T.
\]
The real vectors $a,b$ form an orthonormal basis of $r^\perp$. For every $|z|=1$ use the unitary with rows
\[
 U(z)=\begin{pmatrix}
 r^T\\ A a^T+Bz b^T\\ B a^T-Az b^T
 \end{pmatrix}.
\]
Its first row and column both equal $r$ (as vectors), so the circulation $c(U)=|U_{12}|^2-|U_{21}|^2$ vanishes. The lossless three-port criterion makes $U(z)$ reciprocal. We have $U(z)r=e_1$. For the real antisymmetric generator supported on 23, entry 23 equal to one, the circulation derivative is $-2r_2r_3$, nonzero. Put $u_j=a^Tv^j$, $\nu_j=b^Tv^j$ for $j=2,3$. The two remaining outputs are
\[
 (p_j,t_j,s_j)^T=(p_j,A u_j+Bz\nu_j,Bu_j-Az\nu_j)^T.
\]
Spanning makes the residual two-by-two matrix invertible. Moreover
\begin{equation}\label{eq:nonrealresidual}
 \operatorname{Im}(\bar u_2u_3+\bar\nu_2\nu_3)\ne0.
\end{equation}
Call a bright-port choice \emph{eligible} if $\operatorname{Im}(\bar u_2u_3)\ne0$. We will find the crossing tangent at an eligible choice.

\paragraph{The circle equations.}
Let $m=K_{12}$, $n=K_{13}$, $k=K_{23}$ denote the three complex cyclically oriented (here 13 is upper triangular) independent entries of an offdiagonal skew-Hermitian generator $K$. Set $X=A m+B n$, $Y=z(Bm-An)$. The inverse is $m=AX+B\bar zY$, $n=BX-A\bar zY$. For the remaining two commands, the first-output powers have zero derivative precisely when
\begin{equation}\label{eq:first}
 \operatorname{Re}(Xu_j+Y\nu_j)=0,\qquad j=2,3.
\end{equation}
At an eligible choice, these two equations uniquely determine $X$ as a real-linear function of arbitrary $Y\in\mathbb C$. Because $p_j>0$ and neither residual vector vanishes, both remaining output vectors have full support except at finitely many circle points. Define
\[
 q_j=\nu_j\bar u_j,\quad \delta_j=|u_j|^2-|\nu_j|^2,\quad
 g_j=\operatorname{Im}(zq_j),\quad
 d_j=AB\delta_j+(B^2-A^2)\operatorname{Re}(zq_j).
\]
The remaining two derivatives (on output 2, with output 3 following by normalization) vanish iff
\begin{equation}\label{eq:second}
 d_j\operatorname{Re} k+g_j\operatorname{Im} k=R_j,
 \quad
 R_j=p_j\big[(A^2-B^2)\operatorname{Re}(Xu_j)
       +AB\operatorname{Re}(Xz\nu_j+Y\bar z u_j)\big].
\end{equation}
Indeed $s_j\overline{t_j}=d_j-ig_j$ and the zero derivative condition is $\operatorname{Re}(k s_j\overline{t_j})=p_j\operatorname{Re}(m t_j)$, where \eqref{eq:first} was used to simplify its right side. A direct derivative of the physical circulation gives
\[
 \frac{\ell(K)}{2r_2}=B\operatorname{Re}\big(Y(1+r_1\bar z)\big)
                       -r_3\operatorname{Re} k.
\]
In particular the tangent is reciprocal iff
\begin{equation}\label{eq:T}
 \operatorname{Re} k=T,\qquad
 T=h^{-1}\operatorname{Re}\big(Y(1+r_1\bar z)\big).
\end{equation}

Assume an eligible port has no crossing invisible tangent at any circle point with full-support remaining outputs. We prove a necessary relation. If $\nu_j=0$ for one command, the other cannot have zero $\nu$ by spanning. Since $u_j\ne0$ by eligibility, the $j$-th equation in \eqref{eq:second} fixes
\[
 \operatorname{Re} k=p_j\operatorname{Re}(Y\bar z u_j)/|u_j|^2 .
\]
The other equation can be solved for $\operatorname{Im} k$ at generic $z$. The displayed formula lacks a constant Fourier term in $z$, unlike \eqref{eq:T} when $\operatorname{Re}Y\ne0$. This contradicts the assumption. Thus both $\nu_j$ are nonzero. If $d_2g_3-d_3g_2$ vanishes identically, choose a full-support circle point where at least one $g_j\ne0$. The real two-by-two homogeneous system for $k$ has a nonzero kernel vector with $\operatorname{Re} k\ne0$: it is perpendicular to a nonzero row whose second coefficient is nonzero. Set $X=Y=0$. Then the resulting tangent crosses the circulation boundary, a contradiction.

Otherwise the determinant is not identically zero and, for every $Y$, one may solve \eqref{eq:second} for $k$ on generic circle points. By the no-crossing assumption $\operatorname{Re}k=T$. Eliminate the imaginary part of $k$:
\begin{equation}\label{eq:fourieridentity}
 g_3R_2-g_2R_3=(g_3d_2-g_2d_3)T .
\end{equation}
This is an identity of Laurent polynomials in $z$ on the circle, valid for all $Y$. Extract the coefficient of $z^2$, multiplied by $4i/(AB)$:
\begin{align}
 &(q_3p_2\nu_2-q_2p_3\nu_3)X
 +(q_3p_2\bar u_2-q_2p_3\bar u_3)\bar Y \notag\\
 &\hspace{18mm}=(\delta_2q_3-\delta_3q_2)(r_1/h)\bar Y .
 \label{eq:fourier2}
\end{align}
The coefficient of $X$ is $\nu_2\nu_3(p_2\bar u_3-p_3\bar u_2)$, nonzero by eligibility and $p_j>0$. Consequently $X=C\bar Y$ for some constant $C$. Applying \eqref{eq:first} for every $Y$ forces
\begin{equation}\label{eq:constraint}
 \nu_j=\gamma\bar u_j,\quad j=2,3,\qquad \gamma=-\bar C.
\end{equation}
Necessarily $\gamma\ne0$ and $|\gamma|\ne1$, since the imaginary residual inner product in \eqref{eq:nonrealresidual} is $(1-|\gamma|^2)\operatorname{Im}(\bar u_2u_3)$.

There are two cases where \eqref{eq:constraint} immediately contradicts \eqref{eq:fourieridentity}. First, if $r_1=0$, substituting \eqref{eq:constraint} and $X=-\bar\gamma\bar Y$ into \eqref{eq:fourier2} and canceling the nonzero factor $\gamma(1-|\gamma|^2)\bar u_2\bar u_3$ gives $p_2\bar u_3-p_3\bar u_2=0$, contrary to eligibility. Second, if $r_2=r_3$, then $A=B$. Each $R_j$ and $g_j$ now has only first harmonics, and each $d_j$ is constant. The left side of \eqref{eq:fourieridentity} has only powers $z^0,z^{\pm2}$. But the coefficient of $z^1$ on the right equals $AB(\delta_2q_3-\delta_3q_2)\operatorname{Re}Y/(2ih)$. With \eqref{eq:constraint} its factor
\[
 \delta_2q_3-\delta_3q_2
 =(1-|\gamma|^2)\gamma\bar u_2\bar u_3
                 (u_2\bar u_3-u_3\bar u_2)
\]
is nonzero. Taking $Y$ real nonzero gives a contradiction. This proves that an eligible choice with either $r_1=0$ or $r_2=r_3$ must admit a crossing tangent.

\paragraph{A full-support first command.}
Suppose all three $r_i>0$. The three possible $a$ directions are the normalized projections of the three coordinate vectors onto the real plane perpendicular to $r$. They are three distinct, mutually nonorthogonal lines. The real quadratic form $a\mapsto\operatorname{Im}(\overline{a^T v^2}\,a^Tv^3)$ has nonzero trace on this plane by \eqref{eq:nonrealresidual}. Hence it is not identically zero and has at most two null lines; some projected direction is eligible.

Assume that no eligible port yields a crossing tangent, and choose one eligible direction. In its $a,b$ coordinates \eqref{eq:constraint} holds. A change to another $a$ direction is a real change of orthonormal basis, so its residual projections take the form
\[
 u'_j=c u_j+s\gamma\bar u_j,\qquad
 \nu'_j=\pm(-s u_j+c\gamma\bar u_j),\qquad c^2+s^2=1
\]
with $cs\ne0$ for distinct physical directions. If this other choice is eligible, its assumed failure also requires $\nu'_j=\gamma'\bar u'_j$. The two complex vectors $(u_2,u_3)^T$ and $(\bar u_2,\bar u_3)^T$ are independent by eligibility; comparison of coefficients gives $\mp s=\gamma's\bar\gamma$ and $\pm c\gamma=\gamma'c$ with the same orientation sign. This would require $-1=|\gamma|^2$, impossible. Thus both other choices must be ineligible.

On the other hand
\[
 \operatorname{Im}(\bar u'_2u'_3)
   =(c^2-s^2|\gamma|^2)\operatorname{Im}(\bar u_2u_3).
\]
Relative to bright port 1's basis the two other projected physical axes have absolute slopes $|s/c|=r_3/(r_1r_2)$ and $r_2/(r_1r_3)$, respectively, as follows by taking their dot products with $a,b$. For both to be null directions of this form they must have equal absolute slope $1/|\gamma|$, requiring $r_2=r_3$. But the preceding equal-component case proves a crossing tangent at the chosen eligible port. This contradiction completes the full-support case.

\paragraph{Only sparse commands.}
It remains to handle a genuinely complex spanning triple with no full-support command. No command can be one-supported: each of the other two must overlap its coordinate; different two-element supports would then produce a real Gram cycle, while coincident supports would not span. Therefore all three commands have two-element supports, not all equal. If these supports are distinct, choose any as the first command and choose its missing coordinate as bright port 1. After making $p_j>0$ as above, the overlap between the remaining commands comes only from this missing coordinate. Since $a=e_1$ when $r_1=0$, the nonreal Gram cycle gives eligibility. If two supports coincide, choose the command with the unique other support as first and again use its missing coordinate as bright port 1. Both remaining commands share this missing coordinate and exactly one coordinate with the first. Their components on the latter coordinate are real (after fixing $p_j>0$), so the imaginary overlap again comes entirely from the $u$-coordinate product. Eligibility follows. In both cases $r_1=0$, $r_2,r_3>0$, and the first contradiction following \eqref{eq:constraint} supplies the crossing tangent. Diagonal input rephasings and simultaneous port permutations preserve the orbit distance and known-command output laws, so all these choices translate back to the original physical menu.

In every genuine complex spanning case we have obtained an actual reciprocal operating point and the invisible crossing tangent for two fully supported remaining outputs. The two-path construction of Theorem~\ref{thm:generic-triple} and conditional affinity lower bound then give $\Omega_{\rm menu}(s^{-4})$. Combined with all preceding cases this proves the universal fixed-menu converse. The four-setting sufficient construction and the two-setting exact decision (together with impossibility for a one-dimensional input subspace) were proved earlier.
\end{proof}

%% file: randomized-triple.tex
\section{One randomized phase defeats the four-fixed-setting barrier}
\label{sec:randomized-triple}
The preceding universal converse fixes the menu before selecting
the two comparison devices. It does not give a lower bound for a
menu randomly drawn independently of the unknown device. Here the
distinction is operational: there is a three-setting randomized
design with the sharp trial order. No adaptive choice of phase
from the measured data is necessary.

\begin{theorem}[Three randomized commands suffice]
On the same static lossless three-port model, for every fixed
target error probability $0<\gamma<1/2$, there is a randomized
protocol using exactly the two commands $e_1,e_2$ and one
command $(e_1+e^{i\phi}e_2)/\sqrt2$, with $\phi$ uniform
on $[0,2\pi)$ drawn once independently of the device. At most
$C_\gamma s^{-2}$ independent trials suffice to distinguish
the reciprocal orbit from $\dd(U,\R_3)\ge s$, uniformly over
all unknown unitary $U$, for sufficiently small $s>0$.
Errors are averaged over the private phase and the counts.
The device is fixed independently of that draw. This does not
yield a uniformly valid deterministic triple, nor a lower bound
for two randomized settings. It uses only the physical two-port
illumination and labeled basis-output counts.
\end{theorem}

\begin{proof}
We give the deterministic geometric part first. For a unitary
$U$, write $m_{ij}=\max(|U_{ij}|,|U_{ji}|)$, and denote the two
largest of these three numbers by $a\ge b$. Write
$\eta=\max_{i<j}||U_{ij}|-|U_{ji}||$, and let
$D=\dd(U,\R_3)$. By losslessness the circulation magnitude
$\delta=|\Delta(U)|$ is equal to the absolute power imbalance
on each of the three opposite pairs. We claim that if $D\ge s$
then
\begin{equation}
 b\ge 2s/3,\qquad |\Delta(U)|\ge c\,ab s
 \label{eq:randcycle}
\end{equation}
for an absolute $c>0$. Indeed $\eta\le\sqrt\delta\le b$,
using the middle link for the latter inequality; the phase-tree
alignment bound of Section 5 gives $D\le\eta/2+b$.
If $\eta\ge s/2$, let $m$ be the maximum magnitude on a pair
attaining $\eta$, so $\delta\ge\eta m$. If either of the two
largest links is at most $2m$ then $ab\le2m$; otherwise both
other links have smaller directional magnitude at least half
their maximum (as every magnitude difference is at most $\eta\le m$).
Orthogonality of the two rows of the selected pair bounds the
product of those two other directional magnitudes by $2m$.
Hence $ab\le8m$. This proves the claim in that case.
If $\eta<s/2$, the smaller magnitude of the smallest link is
at least $s-\eta/2$ by the same tree alignment bound.
The three smaller magnitudes are then at least a fixed fraction
of their paired maxima. The stronger tree alignment bound
$D\le\eta/2+|\Delta|/(2 a_- b_-)$, where $a_-,b_-$ are the
two largest smaller magnitudes, yields \eqref{eq:randcycle}.
These derivations do not divide by an unknown vanishing link.

Fix any $U$ with $D\ge s$, and write its first two columns as a
three-by-two array $B$. For a small fixed number $\zeta>0$,
with probability at least $1-C\zeta$ the random phase satisfies
\begin{equation}
 |\operatorname{Im}(e^{i\phi}\overline{U_{i1}}U_{i2})|
 \ge\zeta |U_{i1}U_{i2}|,\quad i=1,2,3.
 \label{eq:phase-good}
\end{equation}
Zero products require no condition. This uses the union bound
on the length of three sets of phase angles near the zeros of
a sine.

Suppose another unitary $V$ has all nine observed magnitudes
within $h$ of those of $U$ at these three settings. For each row
separately, rephase the larger of the two coordinates of $U$
to be nonnegative real, after rotating the second coordinate
by $e^{i\phi}$. Rephase $V$ using the same coordinate.
Write the corresponding true pair as $(A,B_0e^{i\theta})$
in this order, with $A\ge B_0\ge0$. If $A\le C_0 h$, both
entries are already $O(h)$, for both rows. Otherwise the three
magnitudes determine the real part of the second coordinate
by the identity
\[
 \operatorname{Re}(B_0e^{i\theta})=
 (|A+B_0e^{i\theta}|^2-A^2-B_0^2)/(2A).
\]
Because each amplitude, including the sum, is bounded by $2A$,
changes of at most $h$ in the normalized measurements change
this real coordinate by $O(h)$; the same bound holds for the
larger entry itself. The squared imaginary magnitude changes
by at most $C(B_0+h)h$, using also the bound on the smaller
coordinate's modulus. If $B_0$ exceeds a constant times $h$,
condition \eqref{eq:phase-good} gives imaginary magnitude at
least $\zeta B_0$; divide the squared difference by the sum
of the two nonnegative magnitudes to obtain imaginary
absolute-value error $O_\zeta(h)$. If $B_0=O(h)$ the result
is automatic. Thus, up to a row phase, each row of the first
two columns of $V$ is within $C_\zeta h$ of either the true row
or its reflected row
\begin{equation}
 (\overline{U_{i1}},e^{-2i\phi}\overline{U_{i2}}).
 \label{eq:row-reflect}
\end{equation}
This conclusion holds also when the anchor is the second
coordinate, because conjugation in the rotated two-column
coordinates commutes with swapping the anchor and is defined
only up to a common row phase.

For any array $X=(x,y)$ of two complex columns, define the
polynomial completion $C(X)=(x,y,\overline{x\times y})$,
where the cross product is complex bilinear. On isometric
columns it is unitary and agrees with the original unitary
up to a phase of the third column. It is Lipschitz on
bounded arrays. Multiplying the rows of $X$ by a diagonal
unitary induces the same row phases of $C(X)$ and an additional
third-column phase (the conjugate determinant of the row phase
matrix). In particular the modulus of the oriented triangle
difference for $C(X)$ is unaffected. Applying
\eqref{eq:row-reflect} to all rows produces an array $B_S(\phi)$,
where the subset $S$ denotes reflected rows; the completed
matrix is within $C_\zeta' h$ of $V$ after these harmless
diagonal phases. Reflecting all rows, including undoing the
shared input phase, is global conjugation and diagonal phases
of the completion. It preserves both reciprocity and distances
to its orbit. Up to that operation, any subset in three rows
is either empty or one of three singletons. For the empty
subset, closeness to a reciprocal $V$ is impossible when
$C_\zeta' h<s$ by the definition of $D$.

For the singleton $S=\{j\}$ let
$f_j(\phi)=\Delta(C(B_{\{j\}}(\phi)))$.
This is a Laurent polynomial in $e^{2i\phi}$ of uniformly
bounded degree (in fact each oriented product contains only
one second-column factor and one conjugated cross-product
factor). At a phase where the two entries of row $j$ in the
rotated coordinates have real relative phase, the reflected row
is just a scalar phase times the original row. Such a phase
exists even if one entry vanishes. Consequently
$\sup_\phi|f_j(\phi)|\ge |\Delta(U)|$ for each $j$.
This fact does not require $C(B_{\{j\}}(\phi))$ to be unitary
for arbitrary $\phi$.

If the indicated $V$ is reciprocal, its magnitudes on each
opposite pair are bounded by $m_{ij}+h$ since at least one
direction is measured by the first two basis commands.
The completion close to $V$ therefore has all opposite-pair
magnitudes at most $m_{ij}+C_\zeta''h$ as well. By
\eqref{eq:randcycle}, both $a,b$ exceed $2s/3$.
Telescoping the two triple products against $V$, whose triangle
difference vanishes, gives, whenever $h\le s$,
\begin{equation}
 |f_j(\phi)|\le C_\zeta''' ab h.
 \label{eq:rand-small}
\end{equation}
Each telescoping term contains at most the product of the
largest two distinct opposite-link maxima, both before and
after the $O_\zeta(h)$ perturbations. This step is why the
argument is uniform on dark ports, not just away from zero
entries.

For completeness, bounded-degree Laurent polynomials have
a uniform relative small-value estimate on the circle:
for degree bound $d$ there are constants $C_d,\nu_d>0$ such that
a nonzero such polynomial $f$ satisfies
$\Pr(|f|\le\epsilon\sup|f|)\le C_d\epsilon^{\nu_d}$.
Multiply by a unit monomial to obtain an ordinary polynomial
of degree at most $2d$. If the sublevel arc set has measure
$\ell>0$, one of two semicircles contains at least $\ell/2$
of it. Select $2d+1$ ordered measure quantiles in that
semicircle, whose chord distances for adjacent quantiles
are at least a constant times $\ell/(2d+1)$.
Lagrange interpolation on the full circle bounds the supremum
by $C_d\ell^{-2d}$ times the sublevel value. Rearranging
gives the stated estimate; constants and degree-zero cases
are immediate. The double-angle parameter here has uniform
circle law. Combining with \eqref{eq:randcycle} and
\eqref{eq:rand-small}, the probability of any singleton
reciprocal comparison on the good-phase event is at most
$C_\zeta(h/s)^{\nu_d}$. This includes a comparison chosen
after seeing both $\phi$ and the data; it was not fixed in
advance. Choose $\zeta$ sufficiently small in terms of
$\gamma$, then $h/s$ sufficiently small, to make the total
exception probability below $\gamma/2$.

Finally take $n$ independent shots at each of the three commands.
For every categorical probability $p$, the empirical frequency
$\widehat p$ satisfies
$\mathbb E(\sqrt{\widehat p}-\sqrt p)^2\le1/n$:
for $p>0$ use squared frequency error divided by $p$;
for $p=0$ the empirical frequency vanishes. Thus by Markov
and the nine-coordinate union bound, sufficiently large
$n=C_\gamma s^{-2}$ estimates all nine magnitudes within
$h/2$ with probability exceeding $1-\gamma/2$, uniformly in
$U,\phi$. Accept if a reciprocal unitary exists with
magnitudes within $h/2$ of the empirical ones; this is a
closed finite-dimensional feasibility test, not an extra
physical command. At a true null it accepts on the estimation
event. At a separated alternative any accepted candidate
would match the true magnitudes within $h$, excluded with the
probability just established. This proves the uniform randomized
three-setting bound. The earlier unrestricted coherent
two-world lower bound gives the sharp $s^{-2}$ order.
\end{proof}

This result separates the minimum fixed menu from random drawing
of even a single phase. The null is not allowed to depend on that
draw. It proves a new resource tradeoff, not a contradiction to
the fixed-menu adversarial converse; neither the two-randomized
setting count nor unknown random phase offsets is settled.

%% file: diffuse-two.tex
\section{Why diffuse randomization of only two commands cannot work}
\label{sec:diffuse-two}
The successful randomized triple in the preceding section
is highly structured: two commands are fixed physical basis
vectors. One might instead use two generic random coherent
commands and arbitrarily precise counting. We exclude this
strategy, including bounded-density adaptive variants. In
contrast to the fixed-menu quartic shot lower bound, the new
obstruction holds even if exact output probabilities are
revealed, and concerns the error averaged over the private
randomization against a device fixed before it.

Let $v,w$ be normalized commands, with irrelevant overall
phases quotiented or retained, and let
$F_{v,w}(U)$ denote the first two labeled output probabilities
for each command (the omitted output follows by normalization).
Use normalized rotationally invariant probability measure
on each complex unit sphere, and write $\mu_0$ for their product.
The probability map is real analytic on the unitary group and
in both commands. Denote by $c(U)=|U_{12}|^2-|U_{21}|^2$
the circulation test; $c(U)=0$ is equivalent to reciprocity
on the three-port lossless class as proved above.

\begin{theorem}[Diffuse two-command obstruction]
\label{thm:diffuse-two}
For each fixed finite density bound $K$, no pair of randomized
commands with joint law dominated by $K\mu_0$ can solve the
lossless reciprocity decision uniformly as the orbit separation
$s\downarrow0$, even if the two exact probability vectors are
available. This remains true for a first command with density
at most $K$ relative to the uniform measure and an adaptively
chosen second command whose conditional density, given the
first command and first observed record, is at most $K$ relative
to the uniform measure. Both laws may vary with $s$.
More precisely there are priors on reciprocal unitaries and on
unitaries of orbit distance at least $s$ such that the total
variation between their two-command data laws tends to zero
uniformly over those designs. Hence the worst of the two
error probabilities has lower limit at least $1/2$.
The same conclusion holds for a fixed (possibly singular)
independently drawn pair distribution provided the rank-five
condition in the proof holds almost surely at the specified
reciprocal point. No lower bound is asserted for arbitrary
singular randomization, including designs on physical planes,
or unrestricted adaptive commands.
\end{theorem}

\begin{proof}
Take the real symmetric orthogonal matrix
$U_0=I-2hh^T$, $h=(1,1,1)^T/\sqrt3$. All its entries
are nonzero. The tangent of the circulation at $U_0$ is a
nonzero real linear functional on left skew-Hermitian
generators: choose the real antisymmetric generator with
$K_{13}=1,K_{31}=-1$ and all other entries zero. Then
$dc(KU_0)=2(U_0)_{12}(U_0)_{32}\ne0$.

We show that the differential in $U$ of $(F_{v,w},c)$ has
rank five at $U_0$ for almost every $(v,w)$ under $\mu_0$.
To prove that a rank-five minor is not identically zero,
it suffices to choose one pair. Choose a skew-Hermitian
generator $K$ with a simple spectrum, $dc(KU_0)\ne0$,
and two normalized eigenvectors $y_1,y_2$ with all entries
nonzero and at least two of the numbers
$\overline{(y_1)_j}(y_2)_j$ not collinear over $\mathbb R$.
Such $K$ exist: the nonzero tangent condition is open dense
in the real vector space of skew-Hermitian matrices, and the
simple-spectrum and eigenvector conditions are also open dense.
For the latter, choose eigenvalues distinct and vary the
orthonormal eigenbasis. The failure conditions are real
analytic equalities not identically satisfied (the first
two columns of the three-dimensional Fourier matrix
meet them strictly). Conjugation of a simple diagonal
matrix by nearby unitaries thus makes the eigenvector
condition dense. Set $v=U_0^*y_1$, $w=U_0^*y_2$.

At this pair $F_{v,w}$ has rank four: infinitesimally specify
any two probability variations in each normalized output
vector. The corresponding magnitude variations are well
defined because all its entries are nonzero. The change in
the complex Gram entry $\langle y_1,y_2\rangle=0$ due to
these variations can be canceled by varying their relative
component phases, because the vectors
$i\overline{(y_1)_j}(y_2)_j$ span $\mathbb C$ over
$\mathbb R$. This yields a first-order tangent to the
orthonormal two-frame manifold with the prescribed
probability derivatives. It extends to a tangent of a
unitary: complete the frame and use the skew-Hermitian
extension of its prescribed first two columns, which is
consistent exactly by differentiation of orthonormality.
On the other hand the particular direction $KU_0$
is invisible to both commands because $Ky_i$ is a purely
imaginary scalar multiple of $y_i$. It is visible to
$c$. Thus the five differential rows are independent.
Now in any fixed real basis of the nine-dimensional
skew-Hermitian generator space, the differential entries are
polynomials in real and imaginary command coordinates.
At least one five-row minor is nonzero at the constructed
pair. A nonzero real analytic function on the connected
product of unit spheres has a zero set of volume zero.
This proves the rank assertion for almost every pair.

By the analytic implicit function theorem choose a local
coordinate chart $U(x,a)$ near $U_0$ with $c(U(x,a))=a$,
where $x$ ranges in an open connected ball in $\mathbb R^8$,
and $(x,a)=(0,0)$ gives $U_0$. Choose a nonnegative smooth
compactly supported density $f(x)$ in that ball, of integral
one. This is the \emph{same} density for every command pair
and for both hypotheses and every sufficiently small $s$.
The null prior is $U(x,0)$ and the alternative prior is
$U(x,4s)$, reducing the chart and $s$ if necessary.
For any reciprocal amplitude comparator with entries bounded
by one, each power difference from the unitary is at most
twice the corresponding amplitude difference. Therefore
$|c(U)|\le4\operatorname{dist}(U,\mathcal R_3)$ in
the maximum-entry amplitude norm used here, and the alternative
prior is supported on separation at least $s$.
No alignment or device choice can depend on the privately
drawn commands.

Fix a pair with the rank-five property. The map
$x\mapsto F_{v,w}(U(x,0))$ has rank four at $x=0$,
because its differential on the tangent of $c=0$
has rank four. Its rank is four at almost every
$x$ in the chosen connected chart by real analyticity
again. The pushforward of $f(x)\dd x$ under
$x\mapsto F_{v,w}(U(x,a))$ hence converges in total
variation as $a\to0$ to its pushforward at $a=0$.
Here is a direct justification that does not require
uniform regularity over the command pair. At every regular
point choose four unused domain coordinates such that
the map combining the four output probabilities and those
four coordinates is locally a diffeomorphism, also for all
sufficiently small $a$, by the inverse function theorem
with parameters. Cover all but arbitrarily small prior
mass by finitely many such patches and smooth compactly
supported partition weights. In each patch the ordinary
change-of-variables formula gives continuous compactly
supported joint densities converging in $L^1$ as $a\to0$;
one can choose common smaller coordinate neighborhoods and
extend by zero because the partition weights vanish
near their boundary. Integrating out the unused coordinates
is a contraction of $L^1$. The two residual measures have
arbitrarily small mass, proving the total variation claim
for the full prior. All charts and small thresholds here
may depend on the fixed pair.

Now draw both commands from $\mu_0$ independently of $x$.
The joint total variation $d_s$ of menu and exact records
equals the average of the conditional total variations.
The preceding statement holds $\mu_0$ almost everywhere
and the integrand is bounded by one. Dominated convergence
gives $d_s\to0$. With any independent two-command design
of density at most $K$, the joint distributions are merely
reweighted by the same nonnegative function bounded by $K$;
the total variation is at most $K d_s$, uniformly even
for varying designs.

For conditional sampling, first give the algorithm the exact
probabilities of the first command (actual counts, and any
randomized stopping or auxiliary randomization for that
command, can be generated from them by the same probability
kernel under both hypotheses). Under the reference design
append these records to the joint data with the independent
second command; total variation cannot increase. Now weight
by the actual first-command density and the conditional
second-command density given the first transcript. These
weights are the same known functions of the recorded data
under both hypotheses; their product is bounded by $K^2$.
Thus the joint total variation is at most $K^2d_s$.
Any further output counting and postprocessing is another
common probability kernel. The two-prior testing error
sum is at least one minus this total variation, and the
worst composite error is at least half that sum. For a
fixed singular law satisfying the rank condition the same
dominated convergence applies directly with that law in
place of $\mu_0$.
\end{proof}

This rules out diffuse sampling of two arbitrary coherent
commands even at infinite precision, while the two physical
basis commands suffice at infinite precision (but require
quartic counting cost in the worst case). The three-command
randomized sharp construction exploits a singular, physically
anchored menu. The exceptional rank-deficient menu set,
and especially designs supported on it or increasingly
concentrated as $s$ vanishes, have not been classified by
this argument. It does not settle the optimum over all
two-command randomized or feedback-based designs.